\documentclass[11pt,a4paper]{article}
\usepackage[width=153mm,height=243.5mm,headheight=15pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{upquote}
\usepackage{capt-of,booktabs,fancyvrb,fancyhdr,needspace}
\usepackage{tikz}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Shellability and Positive Möbius Expansions in the Dyck Pattern Poset},pdfauthor={Zelin Li}}
\newcommand{\shorttitle}{}
\newcommand{\thname}{Theorem}
\newcommand{\lemname}{Lemma}
\newcommand{\prname}{Proposition}
\newcommand{\corname}{Corollary}
\newcommand{\exname}{Example}
\newcommand{\abname}{Abstract}
\newcommand{\kwname}{Keywords}
\newcommand{\msname}{2020 Mathematics Subject Classification}
\newtheoremstyle{result}{7pt plus 2pt}{6pt plus 2pt}{\theorembody}{}{\bfseries}{.}{.5em}{}
\newcommand{\theorembody}{\itshape}
\theoremstyle{result}
\newtheorem{theorem}{\thname}[section]
\newtheorem{lemma}[theorem]{\lemname}
\newtheorem{proposition}[theorem]{\prname}
\newtheorem{corollary}[theorem]{\corname}
\theoremstyle{definition}
\newtheorem{example}[theorem]{\exname}
\numberwithin{equation}{section}
\DefineVerbatimEnvironment{codeblock}{Verbatim}{fontsize=\small,xleftmargin=1.3em}
\newenvironment{summaryblock}{\begin{list}{}{\leftmargin=1.6em\rightmargin=1.6em}\item[]\small\noindent\textbf{\abname.}\enspace\ignorespaces}{\par\end{list}}
\newcommand{\paperheading}[1]{\thispagestyle{plain}\begin{center}\LARGE\bfseries #1\par\end{center}}
\newcommand{\frontdata}[1]{\begin{list}{}{\leftmargin=1.6em\rightmargin=1.6em}\item[]\small
\textit{\kwname.}\enspace #1\par
\textit{\msname.}\enspace 06A07, 05E45, 05A15.\end{list}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\begin{document}
\renewcommand{\shorttitle}{Shellability and positive Möbius expansions in the Dyck pattern poset}
\paperheading{Shellability and Positive Möbius Expansions\\[3pt] in the Dyck Pattern Poset}
\vspace{-1em}\begin{center}
\large\href{https://orcid.org/0009-0009-7998-3962}{Zelin Li}\\[1pt]
{\small \itshape School of Mathematical Sciences, South China Normal University}\\[1pt]
\small\href{mailto:20232221104@m.scnu.edu.cn}{\texttt{20232221104@m.scnu.edu.cn}}
\end{center}\vspace{-0.45em}
\begin{summaryblock}
The Dyck pattern poset orders Dyck paths by subsequence containment.
We prove that the order complex of every open interval is pure and shellable.
This strengthens Zixuan He's rational homology theorem and gives
a shelling proof of the sign rule $(-1)^r\mu(A,B)\ge 0$ for endpoints
$A,B$ of semilengths $n,n+r$. The shelling records
when a skipped letter could have replaced a greedy match. This lets us
replace a single word in a chain even when all lower embeddings move.

For $P_n=U(UD)^{n-1}D$, $n\ge 1$, deleting empty columns preserves
the ranks of the restriction faces. Hence every flag $h$-number of
$[P_n,P_{n+r}]$, $r\ge 1$, has nonnegative integer coefficients in
the basis $\binom{n-1}{j}$. For $r\ge 2$ the coefficients of the signed
Möbius value are at least $j!$ for $0\le j\le r$, with strict inequality
for $2\le j<r$. For each fixed $n\ge1$, the maximum of $|\mu(A,B)|$
over comparable pairs of semilengths $n,n+3$ is $(2n+1)n^2$.
For $n\ge2$ only $(P_n,P_{n+3})$ attains it.
Finally, for fixed $r$, the maximum size of a closed interval with
endpoint semilengths $n,n+r$ eventually equals a single polynomial
in $n$ of degree $2\lfloor r/2\rfloor$. For $r\ge4$ we determine
the second term, refining the asymptotic formula of Zixuan He.
For large $n$ and $r\ge4$, both words in every maximizing pair
alternate outside bounded initial and final segments.
\end{summaryblock}
\frontdata{Dyck paths, pattern containment, shellability, flag $h$-vectors, Möbius functions.}

\section{Intervals and results}\label{sec:intro}
A Dyck word is a word on $U,D$ with equally many of the two letters and
nonnegative height at each prefix, where $U$ adds one and $D$ subtracts
one. Its semilength $\ell$ counts the rises $U$. In the Dyck pattern
poset of Bacher et al.~\cite{BBFGPW2014}, we write $A\preceq B$ if
$A$ can be read at strictly increasing positions of $B$. Gaps are
allowed and the deleted letters need not form matched pairs. Different
occurrences of one word give a single element. We include the empty word,
which leaves intervals with nonempty endpoints unchanged.

For $A\preceq B$ put $r=\ell(B)-\ell(A)$. The interval is finite.
Our incidence convention is
\[
 \mu(A,A)=1,\qquad
 \mu(A,B)=-\sum_{A\preceq X\prec B}\mu(A,X)\quad(A\ne B).
\]
Smith~\cite[\S7]{Smith2019} observed a sign pattern in these values.
Bernini, Cervetti, Ferrari and Steingrímsson~\cite[\S4]{BCFS2021}
stated it as Conjecture~2 and suggested that all intervals might be
shellable. See also Cervetti~\cite[p.~73, Conjecture~3.1.2 and
the following paragraph]{Cervetti}. Zixuan He~\cite[Theorem~4]{HeLiteral}
proved Conjecture~2 by showing that for $r\ge2$ the reduced rational
homology of the open word interval vanishes below dimension $r-2$,
with top reduced Betti number $(-1)^r\mu(A,B)$. The same result follows by
specializing He's Schröder theorem~\cite[Theorem~3 and \S4.1]{HeCanonical}
to a top word without horizontal steps.

In the Dyck case, He shells the legal position sets above a fixed embedding
\cite[Appendix~B]{HeLiteral} and passes to words by a homological
argument. Distinct chains of position sets may project to the same
chain of words. We shell the word interval directly, proving the
stronger assertion suggested in~\cite{BCFS2021}.

The top word of the rank-two interval $[UD,UUUDDD]$ contains nine copies of the unique
intermediate word $UUDD$, yet removing one rise and one fall always gives the same word.
Our shelling orders chains of distinct words. It uses occurrences to
compare the chains without counting an extra facet for each embedding.

Let $\Delta(A,B)$ be the order complex of the open interval. Its faces
are chains, including the empty chain. Maximal faces are called facets.
A ridge of a facet is obtained by removing one vertex. A complex is
pure if all facets have the same size. A shelling of a pure complex is
an ordering of its facets in which the intersection of each facet after
the first with the preceding complex is generated by a nonempty
collection of its ridges. A ridge is \emph{old} if some earlier facet
contains it.

\begin{theorem}\label{th:shell}
For all $A\preceq B$ the complex $\Delta(A,B)$ is pure and shellable,
and $(-1)^r\mu(A,B)\ge0$. For $r\ge2$ this integer counts the facets
with every ridge old in the shelling constructed below. Moreover,
for $r\ge2$ the complex $\Delta(A,B)$ is homotopy equivalent to a
wedge of $|\mu(A,B)|$ spheres of dimension $r-2$.
\end{theorem}

We take an empty wedge to be a point. A wedge of $m$ copies of the zero-dimensional sphere has $m+1$
points. In ranks zero and one the only face is the empty face.
Zero Möbius values occur already in rank two. For example, the open
interval $(UD,UUUDDD)$ consists of $UUDD$ alone.

\subsection{Changing the semilength}
Write $[m]=\{1,\ldots,m\}$ with $[0]=\varnothing$. For $r\ge1$ and
$S\subseteq[r-1]$, let $f_S$ count chains in $(A,B)$ with set of
relative ranks exactly $S$. The relative rank of $X$ is
$\ell(X)-\ell(A)$, and $f_{\varnothing}=1$. Define
\[
 h_S=\sum_{T\subseteq S}(-1)^{|S|-|T|}f_T,\qquad
 h_{[r-1]}=(-1)^r\mu(A,B).
\]
The second equality follows by iterating the recurrence. Each chain
with internal ranks $T$ contributes $(-1)^{|T|+1}$ to $\mu$.

For fixed endpoints, He~\cite[\S4.1, Corollary~1]{HeCanonical}
counts chains by their successive rank drops. Taking the differences
between consecutive entries of $\{0,r\}\cup S$ in decreasing order
gives precisely the profile for $f_S$. We ask how $h_S$ varies when
both endpoints grow.

For $n=t+1\ge1$ set
\[
 P_n=U(UD)^tD,\qquad
 M_r(t)=(-1)^r\mu(P_n,P_{n+r}).
\]
Write $\Delta_t g(t)=g(t+1)-g(t)$ and let $S_2(m,k)$ denote a Stirling
number of the second kind counting partitions of $m$ elements into $k$ nonempty blocks, with $S_2(0,0)=1$ and zero outside
$0\le k\le m$.

\begin{theorem}\label{th:positive}
Fix $r\ge1$. For the intervals $[P_n,P_{n+r}]$ and any
$S\subseteq[r-1]$ we have
\begin{equation}\label{eq:main}
 h_S(t)=\sum_{j=0}^r c_{S,j}\binom tj,\qquad
 c_{S,j}=\Delta_t^j h_S(0)\in\mathbb Z_{\ge0}.
\end{equation}
All forward differences are nonnegative for integers $t\ge0$ and vanish in
orders greater than $r$. For $S=[r-1]$ write $a_{r,j}=c_{S,j}$, so
the left side is $M_r(t)$. If $r\ge2$, then
\begin{align}
 a_{r,j}&\ge j! &&(0\le j\le r),\label{eq:fact}\\
 a_{r,j}&\ge j!\bigl(j S_2(r-2,j-1)+S_2(r-2,j-2)\bigr)
 &&(2\le j\le r).\label{eq:factorial}
\end{align}
The latter bound improves the former strictly for $2\le j<r$ and
agrees with it for $j=r$. In particular $M_r$ has degree $r$ for
$r\ge2$, whereas $M_1(t)=1$.
\end{theorem}

For each fixed $t$, nonnegativity of $h_S(t)$ already follows
from~\cite[Theorem~4]{HeLiteral}. Links are joins of order complexes
of open subintervals, so the complex is Cohen--Macaulay over $\mathbb Q$.
Rank selection preserves this property~\cite[\S\S3.4 and~4.1]{Wachs2007}.
Thus for $S\ne\varnothing$, $h_S(t)$ is the top reduced Betti number on the
selected ranks by the reduced Euler characteristic formula.
To compare different $t$ we identify a set of columns in each facet. We can remove
the empty columns while preserving precisely which ridges are old.
Recording the original column positions gives the binomial factor
in~\eqref{eq:main}. For example, Section~\ref{poly:section} gives
\[
 M_4(t)=15+140t+374\binom t2+390\binom t3+141\binom t4 .
\]
These expansions concern specified endpoints. They do not determine
extrema in higher ranks or the maximum cardinality of an interval.

\subsection{A sharp bound with both endpoints free}
In rank two the maximum at lower semilength $n$ is $M_2(t)=n^2$
by \cite[Proposition~10]{BCFS2021} and \cite[Proposition~3.1.10]{Cervetti}. Thus $(a_{2,0},a_{2,1},a_{2,2})=(1,3,2)$
by a change of basis. We settle Conjecture~1 of Bernini et al.~\cite{BCFS2021}, also stated as Conjecture~3.1.1 in \cite{Cervetti}.

\begin{theorem}\label{th:three}
For every $n\ge1$,
\[
 \max_{\substack{A\preceq B\\ \ell(A)=n,\ \ell(B)=n+3}}|\mu(A,B)|
       =(2n+1)n^2,\qquad
 \mu(P_n,P_{n+3})=-(2n+1)n^2.
\]
\end{theorem}

Thus $\Delta(P_n,P_{n+3})$ has the homotopy type of a wedge of
$(2n+1)n^2$ circles. Figure~\ref{fig:graph} shows the open interval
$(UD,P_4)$ inside $[UD,(UD)^5]$ of \cite[Figure~3.1]{Cervetti}.
The four paths of length two between $UUDD$ and $UDUD$ give three
independent cycles. The leaf contributes none.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[every node/.style={draw,rounded corners=2pt,inner xsep=4.5pt,inner ysep=3.4pt,font=\small},line width=.45pt]
\node (a) at (-2.65,0) {$UUDD$};
\node (b) at (2.65,0) {$UDUD$};
\node (z) at (-5.45,0) {$UUUDDD$};
\draw (a)--(z);
\foreach \y/\w in {1.38/UUDUDD,.46/UUDDUD,-.46/UDUUDD,-1.38/UDUDUD}{
  \node (p) at (0,\y) {$\w$};
  \draw (a)--(p)--(b);
}
\end{tikzpicture}
\caption{The graph $\Delta(UD,UUDUDUDD)$ has seven vertices and nine edges.}\label{fig:graph}
\end{figure}

\begin{theorem}\label{cand:eq}
For $n\ge2$ the only ordered pair attaining the maximum in
Theorem~\ref{th:three} is $(P_n,P_{n+3})$. For $n=1$ the lower
endpoint is $UD$ and the possible upper endpoints are $UUDUDUDD$
and $UDUDUDUD$.
\end{theorem}

\subsection{How large can an interval be?}
Bernini et al.~\cite[\S4]{BCFS2021} predict that the maximum interval
size at fixed rank is eventually polynomial. Cervetti~\cite[p.~74]{Cervetti}
discusses polynomiality without specifying a maximum. Counting the
endpoints, we maximize over \emph{both} of them and write
\[
 I_r(n)=\max_{\substack{A\preceq B\\\ell(A)=n,\ \ell(B)=n+r}}|[A,B]|.
\]

He~\cite[Theorem~1 and \S\S2--6]{HeGrowth} determined the leading
term of $I_r(n)$, found its exact value for $r\le3$ and $n\ge1$,
and, for $r\ge2$, bounded the difference between semilength and peak count
at both maximizing endpoints. He left eventual polynomiality open
for $r\ge4$. We prove it and determine the second term.

\begin{theorem}\label{cand:size}
For each $r\ge0$ there are an integer $N_r$ and an integer-valued
polynomial $p_r\in\mathbb Q[x]$ such that $I_r(n)=p_r(n)$ for every $n\ge N_r$.
For $r=2d+e\ge2$, $e\in\{0,1\}$, its degree is $2d$ and its
leading coefficient is $(1+e)/(d!)^2$. More precisely,
\begin{equation}\label{ult:two}
 I_r(n)=\binom{n+e}{d}^{\!2}
      + e\binom{n+d-1}{d}^{\!2}+O_r(n^{2d-2}).
\end{equation}
\end{theorem}

Write $Z_j=(UD)^j$ and $Q_{h,l}=U^h Z_{l-h} D^h$ for $l\ge h\ge1$.
For fixed $r\ge2$ and $n\ge d+1$, the pair $(Q_{d,n},Q_{d,n+r})$
attains the leading term at every level by~\cite[\S3]{HeGrowth}.
For $r=2,3$ the bounds in~\cite[\S5]{HeGrowth} already force
the upper endpoint in the next theorem when $n+r\ge5$.
For higher ranks we locate the departures from alternation
and obtain eventual uniqueness in even rank.

\begin{theorem}\label{cand:shape}
Fix $r\ge2$. For all sufficiently large $n$, the following hold.
For $r=2d$ the unique maximizing pair for $I_r(n)$ is
$(Q_{d,n},Q_{d,n+r})$. For $r=3$ every maximizing upper endpoint is
$P_{n+3}$. For $r\ge4$ each word of every maximizing pair has the
form $LZ_jR$ with $|L|,|R|\le C_r$, where $C_r$ depends only on $r$.
\end{theorem}

The last assertion reduces the problem to finitely many pairs of
end patterns. One pair eventually realizes the maximum throughout.
For $r\ge4$, the family $[P_n,P_{n+r}]$ falls short even in the
leading term.

\subsection{The obstruction to a greedy order}
In subword order a cover can delete a single letter
\cite{McNamaraSagan2012}. Here a cover deletes one letter of each kind
and must respect a height constraint. Even the leftmost embeddings along
a chain need not compose to the leftmost embedding. In
$UD\prec UUDD\prec UDUUDD$ the composite uses positions $0,4$ of the
top word, whereas the direct embedding uses $0,1$ (positions start at
zero). A one-rank change may therefore alter every lower embedding.

We record the most recent level at which a skipped letter could
replace the next match. Section~\ref{sec:order} shows how this record
makes local improvements survive recomputation. In
Section~\ref{sec:shell} fixing any face leaves exactly one saturated
chain immune to improvements. This gives a shelling and a four-pair
test for old ridges. Section~\ref{sec:positive} applies the test to
column deletion and to a family of facets indexed by colourings.
Section~\ref{sec:three} bounds the number of edges in rank three by
analysing two successive embeddings. The peak tests used there also
control individual levels in Section~\ref{sec:size}. Section~\ref{ult:sec}
uses the next term to constrain both ends and two greedy embeddings
to count all interval elements. Returning to $[P_n,P_{n+r}]$,
Section~\ref{poly:section} computes
the leading coefficient using a prefix restriction on a Segre product.

Smith~\cite[Example~26]{Smith2019} shows that this pattern poset is
not closed. His Theorem~57(a) would require a linear order inducing
compatible recursive atom orderings on auxiliary embedding posets.
We work directly with chains of words and make no EL- or CL-labelling
claim for the Dyck pattern poset. Two other shellability results involving Dyck paths concern
different objects. Mühle~\cite[Theorem~3.2]{Muhle} uses rotations at
fixed size in the $m$-Tamari lattice. Mu and Welker~\cite[Theorem~1.2]{MuWelker}
take sets of valleys at fixed size as faces. Here vertices are whole
words and their semilengths vary along each chain.

\section{Greedy embeddings and the chain order}\label{sec:order}
The order is constructed separately for each interval. Projection
(Lemma~\ref{lem:projection}) turns a better pair of positions into
an earlier chain of words. For chains admitting no such change at a
free rank, alignment fixes the occurrences between prescribed ranks
(Lemma~\ref{lem:align}). The gap choices then force the entire chain
(Lemma~\ref{lem:normal}). Prescribing the common face of two facets
will give both the shelling exchange and the old-ridge test
(Proposition~\ref{prop:old}).

\subsection{Restoring a prescribed letter}
Number the positions of a word from zero. For a set $I$ of positions
of $B$, write $B[I]$ for the word they spell in increasing order.
When comparing heights of subwords, use the cuts of $B$, assigning
height increment zero to a missing position.

The following is the one-position case of the minimum completion
rule in~\cite[\S3, (2)--(3)]{HeLiteral}, applied inside $K$.
We include a direct proof.

\begin{lemma}\label{lem:mate}
Suppose $I\subsetneq K$, and $B[I]$ and $B[K]$ are Dyck words.
Any prescribed position in $K\setminus I$ can be restored to $I$ with
a position of the other letter so as to give a Dyck word.
For a prescribed $U$ one can use the rightmost missing $D$, and for
a prescribed $D$ the leftmost missing $U$.
\end{lemma}
\begin{proof}
There are equally many missing letters of both kinds. If the restored
$U$ precedes the restored $D$, each height can only increase.
In the other order, only the cuts between the two lose one unit.
If we chose the rightmost missing $D$, every missing letter after any
such cut is a $U$, with at least one present. The total missing height
is zero, so $I$ stands at least one unit above $K$ at the cut.
If we chose the leftmost missing $U$, the same conclusion follows
because all missing letters before the cut are $D$'s and at least one
is present.
\end{proof}

In particular, one can refine any strict step, in an assigned occurrence,
until every step adds one $U$ and one $D$. Thus the closed interval is
graded by relative semilength. When $r\ge2$ the facets of $\Delta(A,B)$
have $r-1$ vertices and dimension $r-2$. We identify a facet with its
saturated chain including the two endpoints.

\subsection{Masks}
We use the successive leftmost embeddings and gap test
of~\cite[\S1]{HeCanonical}. The history used to order the chains
is introduced in the next subsection.
Write a saturated chain as $C=(X_0,\ldots,X_r)$, from $A$ to $B$.
Start with $E_r$ the full set of positions in $B$.
For $i=r-1,\ldots,0$ read $X_i$ in $E_{i+1}$ using the first available
match for each successive letter. Denote the selected positions by
$E_i$. This leftmost embedding is coordinatewise no later than any
other embedding of the same word into the same host, by induction on
the matched letters. We call $E_i$ a mask.

For $p\notin I$, the gap of $p$ is $g_I(p)=|\{q\in I:q<p\}|$.
Call $p$ \emph{active for $I$} if the next position of $I$ after $p$
exists and has letter $B_p$. For $I\subseteq K$, the embedding $I$ in
$K$ is leftmost exactly when no position of $K\setminus I$ is active
for $I$. Indeed, an active position could replace the next match.
Conversely, the first match that could be taken earlier gives such a
position. In particular, a nonterminal gap of a leftmost occurrence
can contain only one kind of letter from its host.

\subsection{The comparison}
Write $\{u_i,d_i\}=E_i\setminus E_{i-1}$, with letters $U,D$
respectively. For $p\notin E_{i-1}$ define
\[
 \lambda_i(p)=\max\bigl(\{0\}\cup
 \{2h+\epsilon(B_p):0\le h<i,\ p\text{ active for }E_h\}\bigr),
 \qquad \epsilon(U)=2,\quad \epsilon(D)=1.
\]
A positive value specifies the last level of activity and the letter.
The contribution of a level exceeds every contribution of a lower level.
Set
\[
 M_i=\max(\lambda_i(u_i),\lambda_i(d_i)),\quad
 H_i=\max\bigl(\{0\}\cup\{M_k:1\le k<i\}\bigr),\quad
 T_i=
 \begin{cases}
 M_i & M_i\ge H_i,\\
 0 & M_i<H_i.
 \end{cases}
\]
We keep a tie with the previous maximum. This convention will let
several positions of the same priority enter in succession.

Regard a mask as a tuple in increasing order. The chain order compares
the following data lexicographically, with smaller entries first.
\begin{equation}\label{eq:key}
 E_0,\quad
 \bigl(-T_i,\ g_{E_{i-1}}(u_i),\ -g_{E_{i-1}}(d_i),\ E_i\bigr)_{i=1}^r .
\end{equation}
All mask sizes are fixed by rank, and the masks recover every word.
Thus this is a total order. The first three entries of the $i$th
group will be called its rating. To rate a trial pair at step $i$,
use its two positions in place of $u_i,d_i$, leaving all data through
$E_{i-1}$ unchanged.
\subsection{Changing one word}
For $1\le i<r$ put $I=E_{i-1}$ and $K=E_{i+1}$.
A \emph{trial} at rank $i$ chooses one $U$ and one $D$ from
$K\setminus I$, hence one of four pairs, and adjoins them to $I$.
Call the resulting mask $J$. The trial is legal if $B[J]$ is a Dyck
word. It improves the rating if the trial triple is strictly smaller.

\begin{lemma}[Projection]\label{lem:projection}
A legal trial of better rating produces a strictly earlier chain by
replacing $X_i$ with $B[J]$ and recomputing the masks.
\end{lemma}
\begin{proof}
The masks from $K$ upwards are unchanged. View the trial inclusion
of $B[J]$ in $K$ as an increasing map $f$ of position lists, and
the inclusion of $X_{i-1}$ in $B[J]$ as $g$. The composite $fg$
has image $I$, where $fg=f\circ g$. Both $f$ and its recomputed
version $f'$ are indexed by positions of $B[J]$, and both $g,g'$
by positions of $X_{i-1}$. Since $f',g'$ are leftmost, coordinatewise
\[
                      f'g'\le fg'\le fg.
\]
All embeddings between words strictly below the changed
word are fixed as maps of relative indices.

Suppose that some coordinate of $I$ moves left. Every lower mask
moves weakly left. Let $h\le i-1$ be the least index with a changed
mask. If $h=0$, the first entry of~\eqref{eq:key} already decreases.
Otherwise consider the rating in group $h$, immediately before $E_h$.
Inside the unchanged word $X_h$ the relative indices of all masks
below it are fixed by successive leftmost embeddings. Thus the two
new letters of that group, their gaps and every activity test used in
their rating are fixed in these coordinates. Earlier groups, hence
also $H_h$, are unchanged. The first difference is therefore at $E_h$,
which decreases lexicographically.

If $I$ stays fixed, both inequalities are equalities. Strict increase
of $f$ gives $g'=g$, and $f'$ agrees with $f$ on the image of $g$.
Consequently both new positions stay in their trial gaps relative to
$I$, with the same letters. The earlier masks are subsets of $I$, so
the positions also have the same gaps and the same activity relative
to each of those masks. Thus the recomputed rating equals the trial
rating. All preceding data coincide. In either case $B[J]\ne X_i$,
since the original word would reproduce the original key.
\end{proof}
\Needspace{17\baselineskip}
\begin{example}\label{ex:rating}
Consider $UD\prec UUDD\prec UUDUDD\prec UDUDUDUD$.
The first two masks are $(0,3)$ and $(0,2,3,5)$. The table displays
two possible third masks. A dot denotes an unused position.
\[
\begin{array}{@{}l@{\qquad}*{8}{c} @{\qquad}c@{}}
\toprule
 &0&1&2&3&4&5&6&7&(-T_2,g_U,-g_D)\\
\midrule
 B &U&D&U&D&U&D&U&D&\\
 E_0 &U&\cdot&\cdot&D&\cdot&\cdot&\cdot&\cdot&\\
 E_1 &U&\cdot&U&D&\cdot&D&\cdot&\cdot&\\
 E_2 &U&\cdot&U&D&U&D&\cdot&D&(0,3,-4)\\
 E'_2&U&D&U&D&U&D&\cdot&\cdot&(-1,3,-1)\\
\bottomrule
\end{array}
\]
Position $1$ is active for $E_0$ and inactive for $E_1$. Taking it
with position $4$ produces $UDUDUD$ and leaves both lower masks fixed.
The gain in $T_2$ outweighs the loss in the $D$ gap. In the chain
$UD\prec UUDD\prec UUUDDD\prec UUDUDUDD$, changing the third word to
$UUDUDD$ moves $E_0$ from $(0,4)$ to $(0,2)$. The very first mask then
decides the comparison.
\end{example}

\section{A shelling in every rank}\label{sec:shell}

Fix some ranks, always including $0$ and $r$, and prescribe the words
there. A saturated chain through these words is \emph{normal} if no legal
trial of better rating exists at an unprescribed rank. If there are any
such chains through the prescribed words, the earliest one is normal
by Lemma~\ref{lem:projection}. We show that this condition determines it.

\begin{lemma}[Alignment]\label{lem:align}
Suppose that $s<t$ are consecutive prescribed ranks of a normal
chain. For $s\le h\le t$, $E_h$ is the leftmost copy of $X_h$ in $E_t$.
\end{lemma}
\begin{proof}
Otherwise choose the largest $h$ for which this fails. Take the first
step $j>h$ adding some position $p$ active for $E_h$. Such a step
exists by the gap criterion, and $j\ge h+2$ by adjacent greediness.
The label $\lambda_j(p)$ records level $h$, since activity at a higher
level would contradict maximality of $h$. Every label used to form
$M_1,\ldots,M_{j-1}$ is smaller. Indeed a contribution from level $h$
would contradict minimality of $j$, and one from above $h$ would again
contradict maximality of $h$.

Apply Lemma~\ref{lem:mate} between $E_{j-2}$ and $E_j$ to try $p$
at step $j-1$. Its label there still records $h$, since $h\le j-2$.
It exceeds both $H_{j-1}$ and $M_{j-1}$. The trial is legal and
strictly improves the rating at $s<j-1<t$, a contradiction.
\end{proof}

\begin{lemma}[Two gaps]\label{lem:gaps}
Suppose $I$ is leftmost in $K$, and $B[I]$ is a Dyck word.
For a legal insertion from $K\setminus I$ of one letter of each
kind, their two gaps in $I$ determine the resulting word.
\end{lemma}
\begin{proof}
Different gaps specify the order. If the gaps agree, the two letters
must be in the terminal gap by the leftmost condition. As $B[I]$ ends
at height zero, the only legal order there is $UD$.
\end{proof}
\begin{lemma}[Uniqueness]\label{lem:normal}
For any prescribed words and ranks there is at most one normal chain.
\end{lemma}
\begin{proof}
Compare two normal chains that agree through rank $s$, initially $s=0$.
Let $t$ be the next prescribed rank. Work in the position list of
$X_t$, which is common to both chains. Lemma~\ref{lem:align} fixes $E_s$ in this
list, and successive leftmost embeddings fix all lower masks. Thus
both chains have the same history through $s$, including $H_{s+1}$,
regardless of how $X_t$ is embedded higher up.
By Lemma~\ref{lem:align}, for $p\in E_t\setminus E_s$ no level $h\ge s$
can contribute to its label before it enters. Thus it has the same
label at all its possible earlier insertion times in the segment,
namely $\lambda_{s+1}(p)$. Let $Q$ be the largest of these labels.
Take this maximum once over all of $E_t\setminus E_s$. It is not
reset when a position enters.

\smallskip\noindent
\emph{Which letters have priority?}
If $Q=0$ or $Q<H_{s+1}$, all scores $T_i$ in the segment vanish.
Otherwise call the positions of label $Q$ preferred. They all have
the same letter, by parity. Each step containing a preferred position
has $T_i=Q$, since the running maximum cannot exceed $Q$.
Each step takes at most one such position. They must occupy an initial sequence of steps. For if a step missing
a preferred position immediately precedes a step containing one,
Lemma~\ref{lem:mate} restores it one step earlier with a legal partner.
This raises $T_i$ to $Q$ at a free rank. After the first preferred
position has entered, a step without one has $T_i=0$. Thus $T_i$
has only two possible values in the segment. If there are no preferred
positions we regard all positions as ordinary.

\smallskip\noindent
\emph{Which gaps are used?}
Separate each letter into its preferred and ordinary groups.
Whenever two consecutive steps $i,i+1$ add $U$'s of the same group,
\[
             g_{E_{i-1}}(u_i)\le g_{E_{i-1}}(u_{i+1}).
\]
Otherwise keep $d_i$ and use $u_{i+1}$ at step $i$. Moving a $U$ left
can only raise heights. The preferred status of the pair is unchanged,
so $T_i$ is unchanged as well. Indeed a step with a preferred
letter scores $Q$, and every other step in this normal segment scores
zero. In the latter case the threshold already exceeds all remaining
labels, or all those labels vanish. Its first gap is strictly better,
contrary to normality. Similarly two successive $D$'s of the same
group must satisfy
\[
             g_{E_{i-1}}(d_i)\ge g_{E_{i-1}}(d_{i+1}).
\]
Here moving a $D$ right preserves legality, and the $U$ gap stays fixed.
Passing from the gaps of a mask to those of a submask preserves weak
order because each finer gap lies within one coarser gap. Within a
letter, each group occupies consecutive steps. Project the consecutive
inequalities for the rest of the group to the mask just before the
current step. It follows that each $U$ uses the leftmost available gap
of its current group, and each $D$ the rightmost. This statement specifies
a gap even if several positions occupy it.

\smallskip\noindent
The groups and their initial positions are therefore common to the
two chains. At each step the forced gaps determine the next word by
Lemma~\ref{lem:gaps}. Alignment then determines its mask inside $X_t$,
so both chains have the same remaining positions. Induct over the
steps and then over the prescribed segments.
\end{proof}

For example, take $B=UDUDUUDDUDUD$, $X_0=UDUD$ and prescribe
$X_1=UUDDUD$. In the normal completion, $E_0=(0,3,8,9)$ and
$E_1=(0,2,3,6,8,9)$. Of the remaining positions, $4,5$ have label
$2$, position $1$ has label $1$, and the others have label zero.
The second preferred rise keeps its score by the tie rule.
\[
\begin{array}{c|ccc}
i&2&3&4\\ \hline
(u_i,d_i)&(4,11)&(5,7)&(10,1)\\
(M_i,H_i,T_i)&(2,0,2)&(2,2,2)&(1,2,0)
\end{array}
\]

\begin{proposition}\label{prop:old}
Order the facets by \eqref{eq:key}. This is a shelling.
The ridge omitting rank $i$ is old exactly when a legal trial at $i$
improves the rating. In particular it is old whenever $E_{i-1}$ fails
to be leftmost in $E_{i+1}$.
\end{proposition}
\begin{proof}
Given an earlier chain $C$ and a later chain $D$, prescribe their common
vertices and both endpoints. The earliest chain with these prescriptions
is normal. Since $D$ is later, it fails normality by
Lemma~\ref{lem:normal}. Lemma~\ref{lem:projection} changes one
unprescribed word of $D$ to give an earlier chain $F$. Writing chains
as their sets of interior vertices, we have
\[
                    C\cap D\subseteq F\cap D=D\setminus\{x\}
\]
for a vertex $x\notin C$. This is the shelling criterion
\cite[Lemma 2.3]{BW1996}. Comparing with the first facet gives at
least one old ridge for each later facet.

Now prescribe every rank except $i$. Being later than the first
completion is equivalent to the ridge being old. With only rank $i$
free, normality asks exactly that no legal trial improves the rating
at $i$. The first completion is normal, and uniqueness and projection
give the equivalence. Trials at fixed ranks play no role here. The last assertion follows from Lemma~\ref{lem:align} with
$s=i-1$ and $t=i+1$.
\end{proof}
For the first chain of Example~\ref{ex:rating} the pair at step one
is $(2,5)$. The other available rise and fall are $4,7$. All four
positions have activity label zero relative to $E_0$. Rise $2$ is
in gap $1$, rise $4$ in gap $2$, and both falls in gap $2$.
Thus no first-step rating improves. At step two the displayed trial
does improve the rating, so only the ridge omitting rank two is old.

\begin{proof}[Proof of Theorem~\ref{th:shell}]
For a facet $C$ let $R(C)$ be the set of ranks of vertices whose
deletion gives an old ridge. A subface of $C$ first appears there
exactly when it contains every vertex of $C$ indexed by $R(C)$.
Indeed any previously seen subface lies in an old ridge by the
exchange property, and every face in an old ridge was seen before.
For positive $r$ there is one subface of $C$ with any prescribed rank
set $S$. Counting at first appearance and inverting gives
\begin{equation}\label{eq:restriction}
       f_S=\#\{C:R(C)\subseteq S\},\qquad
       h_S=\#\{C:R(C)=S\}.
\end{equation}
This is the restriction-face description for a balanced shellable
complex, with colours given by ranks
\cite[Proposition~3.6]{Stanley1979Balanced}.
Using the full rank set proves the sign and the count. The diagonal
has $\mu=1$. The homotopy statement follows from the sphere-wedge
theorem for shellable complexes \cite[Theorem 3.1.3]{Wachs2007},
since the homology facets are precisely the facets with every ridge
old, all of dimension $r-2$.
\end{proof}

For $r\ge2$, pure shellability also implies Cohen--Macaulayness
over every field \cite[\S4.1]{Wachs2007}. By the wedge description
the reduced integral homology vanishes outside dimension $r-2$,
where it is free of rank $|\mu(A,B)|$. For instance, in rank two the first facet accounts for one
point, and each further facet contributes one generator of reduced
homology.

Once the masks and history are known, each internal rank offers
two rises and two falls from the adjacent steps. One of the four
pairs is current, leaving at most three alternatives to test.
This count of trials at a rank excludes the time for
computing the history or testing legality.

\section{Positive Newton expansions}\label{sec:positive}

In this section take $t=n-1\ge0$, $r\ge1$ and endpoints
\[
                 P_n=U(UD)^tD,\qquad P_{n+r}=U(UD)^{t+r}D .
\]
We keep the outer letters in this section. The last letter of the
lower word need not be matched to the last position of the upper word
by the masks in Section~\ref{sec:order}.

\subsection{Deleting empty columns}
We use the deletion marks of~\cite[\S1]{HeCanonical}, numbering
from the bottom, and track the old ridges as the word grows.
Mark a position of the top word by the first index $i$ of a mask
$E_i$ containing it. A zero denotes a permanent position. Each mark
$i>0$ occurs on one $U$ and one $D$. Conversely, with these
multiplicities, let $E_i$ consist of all positions whose marks are
at most $i$. A marking encodes a facet if the permanent word is $P_n$,
the word read on each $E_i$ is a Dyck word and each inclusion
$E_{i-1}\subset E_i$ is the leftmost embedding of these two words.
In that case downward induction recovers the masks uniquely.

The first $U$ is permanent, since every word begins with $U$ and each
embedding is leftmost. Set aside this $U$ and the last permanent $D$.
The remaining permanent letters spell $(UD)^t$. Cut the top word just
after the first $U$ and after each of these $t$ permanent copies of $UD$.
The $t$ pieces between consecutive cuts will be called columns.
Writing an underline for a permanent letter, they have the form
\begin{equation}\label{eq:column}
      (UD)^x\,\underline U\,(DU)^y\,\underline D,\qquad x,y\ge0 .
\end{equation}
Both permanent letters of each column lie in $(UD)^{t+r}$, since
the last permanent $D$ comes later. Alternation forces both gaps to
have even length.
After the last cut there remains $(UD)^h D$ with exactly one permanent
$D$. Consequently $\sum(x+y)+h=r$. A column is occupied if $x+y>0$.
There are at most $r$ occupied columns, and the last piece is never
counted as a column.

\begin{lemma}\label{lem:invariance}
Inserting an empty column at any cut, or removing any empty column,
gives a facet for the shifted parameter, with the same restriction
set. With the index of the inserted column specified, these operations
are inverse.
\end{lemma}
\begin{proof}
The new permanent positions belong to both $E_{i-1}$ and $E_{i+1}$
at each internal rank $i$. Thus the difference of the two masks still
offers exactly the original four pairs. Every mask and every trial
contains both new positions. Insertion
adds a peak $UD$ to its reading, preserving legality in both directions.
For any positive site the first retained letter to its right in any
earlier mask is unchanged, including the case that there is no such
letter. On the left of the insertion this follows because the cut
immediately follows a permanent letter. On the right it is immediate.
This proves the adjacent leftmost tests for the new masks and preserves
all activity labels and running maxima.

The new gap numbers need not equal the old ones. The gaps of two
positive sites on the same side of the cut shift together, and sites
on opposite sides already have a permanent letter between them.
Thus every comparison of gaps used in a rating is preserved, including
ties. Proposition~\ref{prop:old} now gives the assertion about
restriction sets. The inserted positions are exactly the two permanent
letters of the new column. Removing them recovers the original marking.
Uniqueness of the masks gives the inverse on chains of words.
Conversely, any empty column starts just after a permanent letter.
That letter stays between the deleted column and every positive mark
on its left. Marks on the right keep their entire right context. Thus
deletion preserves activity and all ties by the same tests. The final
piece after the last cut is excluded throughout.
\end{proof}

The choice of cut matters. For instance, the chain
\[
 (UD,UUDD,UDUDUD,UUDUDUDD)
\]
has marks $03210213$.
Its first ridge is old, since the alternative $UDUD$ at rank one
precedes $UUDD$. Insert a permanent $UD$ after the third letter of
the top word, outside the prescribed cuts. The new marks $0320010213$
still give leftmost embeddings, with chain
\[
 (UUDD,UUDUDD,UDUDUDUD,UUDUDUDUDD).
\]
The first ridge is now new.
Indeed, keeping rank two fixed, the four possible rank-one words in
shelling order are $UUDUDD$, $UDUDUD$, $UUDDUD$ and $UDUUDD$.
The first $D$ of the original top word now sees a permanent $U$
to its right before the old permanent $D$.

For fixed $r,S$ let $c_{S,j}$ count the facets at $t=j$ with
$R(C)=S$ and every column occupied. Removing all empty columns and
recording the indices of the occupied ones gives a bijection. In reverse, retain these $j$ columns at the prescribed
indices and fill the other positions with empty columns. Thus by
\eqref{eq:restriction},
\begin{equation}\label{eq:shapes}
          h_S(t)=\sum_{j=0}^{r} c_{S,j}\binom tj .
\end{equation}
There is no correction at small $t$ since the binomial coefficient
vanishes for $j>t$. Equivalently, let $N(q,s)$ count the facets at
$t=q+s$ with restriction set $S$ and the first $q$ columns occupied.
Distinguishing whether column $q+1$ is empty gives
\[
 N(q,s+1)=N(q,s)+N(q+1,s),\qquad N(q,0)=c_{S,q}.
\]
Pascal's identity gives, for every $k\ge0$,
\begin{equation}\label{eq:diff}
 \Delta_t^k h_S(t)=\sum_{j=k}^r c_{S,j}\binom{t}{j-k}.
\end{equation}
Setting $t=0$ recovers the coefficients. If $k>r$ the empty sum
is zero. The strict positivity below concerns the full rank set
in the binomial basis.

\subsection{The constant term and old ridges}
Assume $r\ge2$ for the remaining constructions in this section. We first give facets with every ridge old.
Write $F_a=(UD)^a$. For $r\ge3$ take the common prefix $UF_t$
followed by the words $W_i$ below, in order from $i=0$ to $i=r$.
\begin{equation}\label{eq:tower}
 W_{2a}=D F_{2a},\qquad W_{2a+1}=F_{a+1}D F_a
 \quad(i<r),\qquad W_r=F_rD .
\end{equation}
The first two formulas use $i=2a$ and $i=2a+1$, respectively.
Each remainder starts at height one and consists of balanced peaks and
one extra $D$. The words form a saturated chain. Indeed $D F_a F_a$
embeds in $UD F_a D F_a$, and $F_{a+1}D F_a$ embeds in
$D F_{a+1}UD F_a$. For a last step the two corresponding hosts are
$UD F_{2a}D$ and $F_{a+1}UD F_a D$.

To check the ridge at $i+1$, scan $W_{i+2}$ greedily for both $W_i$
and $W_{i+1}$. If the first scan uses a site skipped by the second,
the two leftmost images cannot be nested. This makes the ridge old
by Proposition~\ref{prop:old}. The common prefix $UF_t$ may be
cancelled. For $i+2<r$, the first letter already distinguishes the
scans, as it agrees with $W_i$ and differs from $W_{i+1}$. The same
holds in the final comparison if $i$ is odd. If $i=2a=r-2$, then
$a\ge1$ and the three remainders are
\[
       D F_a F_a,\qquad U D F_a D F_a,\qquad U D F_a F_{a+1}D.
\]
The first scan skips the leading $U$ and the second uses it. Both
consume $D F_a$. The next site is $U$, which the first scan takes and
the second skips. This proves that all ridges are old. At rank two
the remainders $UDD$ and $DUD$ give two different interior vertices,
and the empty ridge of the later one is old.

Taking $t=0$ proves $a_{r,0}>0$. To handle the other coefficients we
use the following simple test. Suppose three consecutive positions within the
alternating factor $(UD)^{t+r}$ of the upper word carry marks
$i+1,i,e$, where $1\le i<r$ and $0\le e<i$. Then the ridge at $i$
is old. The first and third letters agree, and the third is the
first position of $E_{i-1}$ after the first. Thus the first site
is active for $E_{i-1}$. The site
therefore witnesses a failure of the leftmost test across two steps,
so Proposition~\ref{prop:old} applies.

\subsection{From colourings to facets}
\begin{proposition}\label{prop:stirling}
For $r\ge2$ and $2\le j\le r$, inequality~\eqref{eq:factorial} holds.
\end{proposition}
\begin{proof}
Colour the path $1,\ldots,r-1$ by $f(i)\in\{1,\ldots,j\}$ with
neighbours of different colours. Give an isolated vertex colour $d\in\{1,\ldots,j\}$.
Require that the colours used together with $d$ exhaust the palette.
Take $t=j$ and $h=0$ in the column description. In column $p$ place
a pair $UD$ marked $[i+1,i]$ before its permanent $U$ for each
$i$ with $f(i)=p$, in decreasing order of $i$. Additionally place
one $DU$ marked $[r,1]$ immediately before the permanent $D$ of
column $d$. Every column is occupied. The $UD$ pairs supply the marks
$2,\ldots,r$ on $U$ and $1,\ldots,r-1$ on $D$. The $DU$ pair supplies
the two missing marks.

For example, $r=5$, $f=(2,1,2,1)$ and $d=3$ give the following
marking, with column boundaries displayed.
\[
\begin{array}{c|cccccc|cccccc|cccc|c}
 U&U&D&U&D&U&D&U&D&U&D&U&D&U&D&U&D&D\\
 0&5&4&3&2&0&0&4&3&2&1&0&0&0&5&1&0&0
\end{array}
\]
Every positive site here immediately precedes an opposite letter with
smaller mark. In particular the mark following $[i+1,i]$ is smaller
than $i$, since consecutive indices have different colours. This gives
the adjacent leftmost embeddings and makes the ridge at every $i$ old
by the three-site test.

At each level $1\le i<r$ just two inserted pairs are partially
present. The $UD$ pair indexed by $i$ contributes a single $D$ before
the permanent $U$ in its column. The $DU$ pair contributes a single
$U$ before a permanent $D$. Every internal cut in the permanent
word $U(UD)^jD$ has height at least one. Between these two insertions
the height at each such cut changes by at most one, and outside them
the height is unchanged. All other inserted letters present form complete
peaks. Thus even if the extra $D$ comes first, every height is
nonnegative. The endpoints are legal by construction.

To recover $f(i)$, count the permanent column ends before the rise
marked $i+1$ and add one. The same count before the rise marked $1$
recovers $d$. Thus distinct choices give distinct markings and hence
distinct facets.

The number of partitions of a path with $m\ge1$ vertices into $a$
nonempty independent sets is $S_2(m-1,a-1)$.
Indeed one may put the last vertex into any of the $a-1$ parts
avoiding its neighbour or give it a new part. This gives the Stirling
recurrence with initial value one at $(m,a)=(1,1)$.
If the path uses all $j$ colours we may label the parts in $j!$ ways
and choose any $d$. If it uses $j-1$ colours, labelling the parts and
the missing colour gives $j!$ choices with $d$ forced. Thus the total is
\[
 j!\bigl(j S_2(r-2,j-1)+S_2(r-2,j-2)\bigr).
\]
This is also $j!$ times the graphical Stirling number of a path on $r-1$
vertices together with one isolated vertex. For two components,
\cite[eq.~(8)]{GalvinThanh2013} gives $S_2(r-1,j-1)+S_2(r-2,j-1)$
before labelling, the same count by the Stirling recurrence.
The injection into facets gives
\eqref{eq:factorial}.
\end{proof}

There is also an interpretation in terms of the normal ordering of
a Dyck word. With $U=x$, take $w=P_{r-1}UD$. When $r\ge3$, its peaks
in the convention of Engbers, Galvin and Hilyard are $(i,i+1)$ for
$1\le i\le r-2$ and $(r,r)$. Each peak $(a,b)$ contributes a clique on the integer interval $[a,b]$.
Their graph $H_w$ is therefore this same
path together with an isolated vertex. When $r=2$, the two peaks are
$(1,1)$ and $(2,2)$ and the graph has no edges.
By \cite[Section~2.2, Theorem~2.8]{EngbersGalvinHilyard2015}, the
count in \eqref{eq:factorial} is $j! S_w(j)$. Here $S_w(j)$ is the coefficient of
$x^jD^j$ after normal ordering with $Dx=xD+1$.

When $j=r$ the parenthesis in \eqref{eq:factorial} is one. When
$2\le j<r$ it is at least $j$, since a set of size $r-2$ has a
partition into $j-1$ nonempty parts.

For $r\ge3$ group proper colourings from a palette of $t$ colours by
the subset used. The path needs at least two colours. Its first vertex
and the isolated vertex each have $t$ choices, and each subsequent
path vertex has $t-1$. Adding the separate contributions from the
constant term and the linear bound proved next gives
\[
 M_r(t)\ge 1+t+t^2(t-1)^{r-2}\qquad(r\ge3).
\]

\subsection{The linear term}
To treat $j=1$ use a single occupied column and write $L_m$ for
the list $m,m-1,\ldots,1$. The complete markings, including the outer
positions, are
\[
\begin{array}{ll}
 0\quad L_r\quad 0\quad L_r\quad 0\quad 0
          & (r\ \text{even}),\\
 0\quad L_{r-1}\quad 0\ 0\quad L_r\quad 0\quad r
          & (r\ \text{odd}).
\end{array}
\]
In each case the first list ends on $D$ and the second on $U$.
Thus every mark from $1$ through $r-1$ occurs on opposite letters.
For even $r$ this also holds for $r$, and for odd $r$ the last $D$
carries the remaining copy. The first list is nonempty, so the only
column is occupied.

At level $1\le i<r$ both lists contribute alternating suffixes
of length $i$, separated by $U$ for even $r$ and by $UD$ for odd $r$.
The first suffix starts at height one. For even $i$ both suffixes have
net height zero and the second starts with $D$ at height at least one.
For odd $i$ the first loses one unit and the second starts with $U$
and gains one. Thus no cut has negative height. Adjacent greediness
follows from the decreasing lists and the permanent letters following
them, with a possible final insertion at the end. The zero just after the second list occupies the penultimate
position, still inside the alternating factor. Thus the second list
gives the three-site test for every ridge. Hence $a_{r,1}\ge1$.

The constant term and Proposition~\ref{prop:stirling} now complete
the proof of~\eqref{eq:fact}. By~\eqref{eq:diff},
$\Delta_t^r M_r(t)=a_{r,r}>0$ for $r\ge2$, ruling out any expansion
of smaller degree. In rank one the sole face is empty, so $M_1(t)=1$ and $a_{1,1}=0$. This proves
Theorem~\ref{th:positive}.

\section{The sharp rank-three bound}\label{sec:three}

In this section $n\ge1$ and $F=(2n+1)n^2$. Strip the first $U$
and the last $D$ from each word in the interval. The remaining words
are balanced and their prefix heights are at least $-1$. Call these
words admissible. This is an order isomorphism onto the corresponding
interval of admissible words, since
\[
                  UxD\preceq UyD\quad\Longleftrightarrow\quad x\preceq y.
\]
Indeed the internal matches lie strictly between the two outer
positions, which can always be used in the reverse construction.

Let $a,q$ be the stripped endpoints, of semilengths $n-1,n+2$.
Write $S,T$ for the two internal levels of semilength $n,n+1$.
Put $L=|S|$, $H=|T|$, and let $E$ count the pairs $(x,y)\in S\times T$
with $x\preceq y$. The complex is a bipartite graph. By the chain
expansion and Theorem~\ref{th:shell},
\begin{equation}\label{eq:graph}
                   |\mu|=-\mu=E-L-H+1 .
\end{equation}

A balanced word of semilength $m$ has exactly $(m+1)^2+1$ balanced
superwords of semilength $m+1$. Indeed, in its leftmost embedding the
unused $U$ occurs just before one of the $m$ matched $D$'s or in the
terminal gap. The unused $D$ has the opposite description. Each of the
$(m+1)^2$ choices reconstructs such an embedding, with one additional
order when both letters are in the terminal gap. This is bijective by
the gap criterion. In particular
\begin{equation}\label{eq:L}
                              L\le n^2+1.
\end{equation}

This is the upper-cover bound used in the proof
of~\cite[Proposition~10]{BCFS2021} and in~\cite[\S5]{HeGrowth}.
Maximizing interval size only requires controlling $L+H$.
For the Möbius value we must also control the incidence count $E$.

\subsection{Alternating upper interiors}
Let $b,c$ be the two distinct letters in either order. Write $p(w)$
for the number of adjacent $bc$ pairs in $w$. For the second test
we use the slot argument of~\cite[\S2, Lemmas~1 and~2]{BCFS2021}
and~\cite[p.~61, Lemmas~3.1.1 and~3.1.2]{Cervetti} for arbitrary
binary words and either choice of $b$. See also~\cite[\S3]{HeGrowth}.
\begin{equation}\label{eq:tests}
 (bc)^k\preceq w\ \Longleftrightarrow\ k\le p(w),\qquad
 w\preceq (bc)^k\ \Longleftrightarrow\ |w|-p(w)\le k.
\end{equation}
Each matched pair in the first test spans a transition and these spans
are disjoint. Conversely, the transitions are disjoint occurrences.
In the second test an occupied slot $bc$ can carry one letter or two
adjacent letters of $w$. All the adjacent $bc$ pairs can share slots
simultaneously, which gives the minimal number of slots.
Suppose $q=(bc)^{n+2}$. An upper neighbour of $x\in S$ must have
at least $n$ transitions. Put $p=p(x)$. Inserting a letter preserves
the transition count or raises it by one. There is a unique description
of each distinct insertion of $b$ by placing it just before a $c$ or
at the end. Exactly $p+1$ choices preserve the count, namely the end
and those $c$'s already preceded by $b$. Dually one inserts $c$ just
after a $b$ or at the beginning, again with $p+1$ preserving choices.

Exactly $(p+1)^2$ balanced extensions preserve $p$. The preceding
argument gives an upper bound by inserting $b$ first and then $c$,
since any extension can be formed in that order. For the reverse bound
write
\[
       x=c^{v_0}b^{u_1}c^{v_1}\cdots b^{u_p}c^{v_p}b^{u_{p+1}},
\]
where only the exterior exponents may vanish. Increasing one $u$ and
one $v$ independently gives distinct words with the same count.
This argument also applies to $p=0$.

If $p=n$, the only possibility is $x=(bc)^n$. If $p=n-1$, at most
$(n+1)^2+1-n^2=2n+2$ extensions qualify. If $p=n-2$, both insertions
must increase the count. The first has $n-p=2$ choices and the
second has $n+1-(p+1)=2$ choices. With fewer transitions no extension
qualifies. Since $L\ge1$ by refinement, set aside the row $(bc)^n$ if
present, and any one row otherwise. Its degree is at most $H$, while
all other degrees are at most $2n+2$. Hence
\[
                 E-L-H+1\le (L-1)(2n+1)\le F.
\]
This treats both orientations without any complementation of the
height condition.
Take now $a=(UD)^{n-1}$ and $q=(UD)^{n+2}$. Every balanced one-step
extension of $a$ has at least $n-1$ peaks $UD$ and so fits in $q$
by \eqref{eq:tests}. Removing the disjoint peaks leaves at most one
$D$ and one $U$. Reinserting an adjacent $UD$ pair never lowers the
minimum prefix height. Hence all these extensions are admissible,
and $L=n^2+1$. Similarly $T$ consists of all balanced words of
semilength $n+1$ with at least $n$ peaks. They all contain $(UD)^n$.
The row of $(UD)^n$ has degree $H$. Each of the $n^2$ other words
$x$ has exactly $n-1$ peaks. Of its $(n+1)^2+1$ balanced one-step
extensions, exactly $n^2$ preserve the peak count. Every other
extension has at least $n$ peaks and belongs to $T$. This gives
degree $2n+2$ for each such row and substitution into \eqref{eq:graph} gives $F$.

The level counts here agree with~\cite[\S5]{HeGrowth}.
The words of $T$ are precisely the
balanced one-step extensions of $(UD)^n$, so $H=(n+1)^2+1$. Combining
this with $L$ and~\eqref{eq:graph} gives the four flag $h$-numbers for
these endpoints
\[
 (h_{\varnothing},h_{\{1\}},h_{\{2\}},h_{\{1,2\}})
   =\bigl(1,n^2,(n+1)^2,(2n+1)n^2\bigr).
\]

\subsection{Two nested greedy deletions}
Suppose $q$ is nonalternating. Put $N=2n+4$ and $M=N-2$.
Throughout this and the next subsection assume $n\ge4$. A run end is a position
whose successor has the other letter, or the last position of the word.
If a leftmost embedding omits exactly one letter of each kind, each
omission is a run end. A skipped letter followed by an identical letter
would force both to be skipped. Also the omissions can be consecutive
only as the last two letters, since otherwise both would have to differ
from the next match.

For an edge $(x,y)$, read $y$ greedily in $q$ and let $P$ be its pair
of omissions. Next read $x$ greedily in $y$, viewing the two sites in
$P$ as forced skips in $q$. A forced skip is \emph{costly} if its letter
agrees with the next requested letter of $x$ at that moment. After $x$
is exhausted, no skip is costly. In all, the second scan omits two
positions of each kind.
\begin{lemma}\label{lem:cost}
The edges with zero costly skips number at most $4L$. Those with two
number at most $H$. An edge with one costly skip has an injective
encoding $(i,u,d)$, where $i<M$, $q_i\ne q_{i+1}$, and $u,d$
are the positions of the omitted $U$ and $D$ in the leftmost reading of $x$
in the word $v$ obtained by removing positions $i,i+1$ from $q$.
\end{lemma}
\begin{proof}
With no costly skip the scan coincides with unrestricted greedy reading
of $x$ in $q$. Given $x$, choose one of the two omitted positions of
each kind for $P$. This determines $y$.

At a costly skip $i$ the scan still requests $q_i$, so a match must
follow. Thus $i$ has a successor and cannot belong to a final pair of
consecutive forced skips. Its successor is unforced and has the opposite
letter, so the scan skips that letter too. The later match gives $i<M$. With two costly skips, these sites and their distinct successors
account for all four omissions. Hence $y$ determines $x$.

If $i$ alone is costly, delete $i,i+1$. The remaining forced skip is
one the greedy rule already makes. Thus the scan in $v$ is unrestricted.
Its two omissions determine $x$. Of these two, the one with letter
opposite to $q_i$ is the other member of $P$, in the shortened indexing.
Lift its position $j$ to $j$ if $j<i$ and to $j+2$ otherwise.
This recovers $P$ and $y$.
\end{proof}

For example, let $n=4$ and use inner words
$a=UUUDDD$, $x=UUUUDDDD$, $y=UUDUUUDDDD$ and
$q=UUUDUUUDDDDD$. The forced skips in $q$ are $2,11$.
Only $2$ is costly. Removing sites $2,3$ gives $v=UUUUUDDDDD$.
The greedy reading of $x$ now omits $4,9$ in $v$, so the code is
$(2,4,9)$. The omitted $D$ at $9$ lifts to $11$ in $q$, recovering
$P=\{2,11\}$.

\subsection{Bounding the one-cost labels}
Let $f_i$ count the distinct pairs $(u,d)$ in Lemma~\ref{lem:cost}
from edges whose only costly skip is at $i$. It is zero unless
$0\le i<M$ and $q_i\ne q_{i+1}$. Write $q_iq_{i+1}=bc$ in this case.
If the triple starting at $i$ is $bcc$, then the scan must skip
$v_i=c$, since it still wants $b$. Its letter fixes the orientation,
so the other omission is one of the $M/2$ copies of $b$ in $v$.
In particular $f_i\le M/2\le M-1$.
For $bcb$ the site $v_i=b$ is matched. If $i>0$, then $v_{i-1}$
cannot be skipped. Otherwise it failed to match the same pending
request for $b$ and so is a $c$. As the unique omitted $c$ of $v$,
it would be the other forced skip in $q$, consecutive with $i$
away from the terminal pair.

Let $R$ be the run ends of $v$ after excluding $i$ and, if present,
$i-1$. Put $z=|R|$. There are at most $z^2/4$ choices of one position
of each kind. If both $j$ and $j+1$ lie in $R$, their letters in
$v$ differ. Each such $j$ excludes a distinct choice, with the
possible exception $j=M-2$. Counting adjacencies by their right endpoints
 gives $|R\cap(R+1)|$. Thus at least $|R\cap(R+1)|-1$
choices are excluded, allowing once for the terminal exception.
Both $R$ and $R+1$ lie in $\{0,\ldots,M\}\setminus\{i\}$, whence
their intersection has size at least $2z-M$. Partitioning $R$ by
letter gives
\[
 f_i\le |R_U||R_D|-\bigl(|R\cap(R+1)|-1\bigr)
     \le z^2/4-(2z-M)+1,
\]
so
\[
                      4f_i\le z^2-8z+4M+4.
\]
When $1\le z\le K$ and $K\ge7$, the right side is bounded by
its value at $K$ because $(K-z)(K+z-8)\ge0$. For $z=0$ we have
$f_i=0$. Using integrality gives the three bounds
\[
\begin{array}{@{}lccc@{}}
\toprule
 K&M-1&M-2&M-3\\
 \text{upper bound for }f_i&n^2-n+1&n^2-2n+3&n^2-3n+5\\
\bottomrule
\end{array}
\]
for $bcb$ whenever $z\le K$. Here $M-3\ge7$ even at $n=4$.

There is a $k<M$ with $q_k=q_{k+1}$. Otherwise the first $M+1$
letters would alternate, and balance would force the last letter to
continue the alternation. Thus at most $M-1=2n+1$ indices contribute.
For a $bcb$ triple one always has $z\le M-1$, and $z\le M-2$ if $i>0$.
For $i>0$ other than $k-2$ and $k+1$, the repeat forces
$z\le M-3$. Indeed $k=i,i+1$ are impossible for $bcb$.
Thus $k\le i-2$ or $k\ge i+3$. The repeat survives in $v$ at $k$
or $k-2$ respectively, giving a further non-end outside the two
excluded positions.

The two exceptions have different causes. At $i=k-2$ the surviving
repeat starts at $i$ in $v$, a site already excluded. At $i=k+1$
the second letter of the repeat has been removed.
Put $G=n^2-3n+5$ and $J=n-2$. In the $bcc$ case $M-1\le G$
since $(n-1)(n-4)\ge0$. In either case we may allow $G$ per index,
an additional $2J$ at zero and an additional $J$ at each of the two
exceptions, even if an exceptional index is zero or out of range.
Adding the bounds for zero, two and one costly skips from
Lemma~\ref{lem:cost} gives $E\le 4L+H+\sum_i f_i$. Hence
\begin{align*}
 \sum_i f_i &\le (2n+1)G+4J=2n^3-5n^2+11n-3,\\
 E-L-H+1 &\le 3L+1+\sum_i f_i
     \le 2n^3-2n^2+11n+1 < F.
\end{align*}
The final difference is $3n^2-11n-1\ge3$ for $n\ge4$.

\subsection{The three small semilengths}
The finite check in Table~\ref{tab:small} takes all endpoints,
including alternating ones. The last column counts pairs giving
absolute value $F$.
\begin{center}
\begin{minipage}{\linewidth}
\centering
\captionof{table}{Rank-three enumeration for small lower semilengths.}\label{tab:small}
\smallskip
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$&Pairs&Comparable&$\min\mu$&$\max\mu$&Attaining\\
\midrule
1&14&14&$-3$&0&2\\
2&84&83&$-20$&0&1\\
3&660&620&$-63$&0&1\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
For $n=1$ the first row can also be recovered from
\cite[Figure~3.1 and \S3.1.3]{Cervetti}. The figure includes
all upper endpoints with at least three peaks by the slot test,
and the remaining values follow from the one- and two-peak cases.
Appendix A gives the calculation for all three rows, including the endpoint pairs.
This completes the proof of Theorem~\ref{th:three}.

\begin{proof}[Proof of Theorem~\ref{cand:eq}]
For $n\le3$ the program lists exactly the stated pairs. Let $n\ge4$.
The strict bound for a nonalternating interior forces $q=(bc)^{n+2}$.
Equality in $(L-1)(2n+1)\le F$ forces $L=n^2+1$. By the count
preceding~\eqref{eq:L}, every balanced one-step extension of $a$
therefore belongs to $S$. In particular $x=cab$ does, and
$p(x)=p(a)$.

If $p(a)\le n-2$, the degree of $x$ is at most $4<2n+2$.
In the row sum set aside $(bc)^n$ if present and otherwise any
row different from $x$, possible since $L>1$. The remaining sum
is then strictly below its bound. Hence $p(a)=n-1$, giving
$a=(bc)^{n-1}$. If $bc=DU$, consider the further extension $DaU$.
It begins with $DD$ and cannot belong to $S$, a contradiction.
Thus $bc=UD$, and restoring the outside letters gives the stated pair.
\end{proof}

\section{The size of a layer and of an interval}\label{sec:size}
A level is the intersection of an insertion ball and a deletion ball,
restricted to Dyck words. For arbitrary binary words, Bar-Lev, Sabary,
Gershon and Yaakobi~\cite[Theorem~1]{BSGY2021} give the exact maximum
$\sum_{j=0}^{2\min(i,r-i)}\binom{2(n+i)}{j}$ at level $i$,
with $2i$ insertions and $2(r-i)$ deletions. For $r=2d+e\ge2$
each central level then has leading coefficient $4^d/(2d)!$.
Requiring balance and nonnegative prefixes brings this down to
$1/(d!)^2$.

\subsection{Bounds uniform in the endpoints}
Write $N_i(A,B)$ for the number of words of semilength $n+i$ in
$[A,B]$, where $\ell(A)=n$ and $\ell(B)=n+r$. Put $k_i=\min(i,r-i)$.
For $r\ge2$, $d=\lfloor r/2\rfloor$ and $\kappa=1+e$, we first
recover He's leading term~\cite[Theorem~1]{HeGrowth},
\begin{equation}\label{eq:size}
 I_r(n)=\frac{\kappa}{(d!)^2}n^{2d}+O_r(n^{2d-1}).
\end{equation}
\begin{proof}[Proof of \eqref{eq:size}]
At every level,
\begin{equation}\label{eq:upper}
 N_i(A,B)\le \min\left\{
     \sum_{s=0}^i\binom{n+i}{s}^{\!2},\
     \binom{n+r}{r-i}^{\!2}\right\}.
\end{equation}
The second bound chooses the deleted letters of $B$. To see the first,
count all balanced superwords of $A$, ignoring the height condition.
Read $A$ from the left. Each of the $n$ gaps just before a matched
$D$ can hold any number of extra $U$'s and no $D$. The other $n$
nonterminal gaps have the opposite rule. The last gap is an arbitrary
word. If $x,y$ mark extra letters of the two kinds, the generating
function is
\[
 \frac{(1-x)^{-n}(1-y)^{-n}}{1-x-y}
 =\sum_{j\ge0}\frac{(xy)^j}{(1-x)^{n+1+j}(1-y)^{n+1+j}} .
\]
He~\cite[\S2]{HeGrowth} uses this series for the upper bound.
This is the two-letter antichain case of the upper-ideal series
of Björner and Sagan~\cite[Theorem~6.1]{BS2006}. Equivalently, for
$n>0$ subtract the avoidance series of \cite[Theorem~2.2.2]{Cervetti}
for steps $\{1,-1\}$ from the series for all words, with $x=tu$ and
$y=t/u$, then divide out the weight $(xy)^n$ of $A$. Taking $[x^iy^i]$
and writing $s=i-j$ gives the sum in~\eqref{eq:upper}.

Take $n\ge d$ and $m=n-d+i$. For $n\ge d+1$,
He~\cite[\S3]{HeGrowth} takes interiors starting in $U$, ending in
$D$ and having exactly $m-k_i$ peaks. Allowing exterior runs of
$D$ and $U$ and all peak counts from $m-k_i$ to $m$ gives
\begin{equation}\label{eq:lower}
 N_i(Q_{d,n},Q_{d,n+r})\ge\sum_{s=0}^{k_i}\binom{m}{s}^{\!2}.
\end{equation}
Use only words $U^d wD^d$ with $w$ balanced of semilength $m$ and
$p=m-s$ peaks $UD$, $0\le s\le k_i$. The inequalities
$p\ge n-d$ and $2m-p\le n+r-d$ are exactly the two subword tests
for the interior. Deleting the $p$ disjoint peaks leaves $s$ letters
of each kind. Reinserting peaks cannot lower the minimum height, so
$w$ stays above or on $-s\ge-d$. This proves inclusion. With several
outer pairs the construction need not exhaust the level.

For the count, write $w=D^{v_0}U^{u_1}D^{v_1}\cdots
U^{u_p}D^{v_p}U^{u_{p+1}}$. Only the outside exponents may vanish.
For each letter distribute $s$ extra copies among $p+1$ runs, giving
$\binom{m}{s}$ possibilities independently. This includes $p=0$.

For fixed $r$ the bounds at level $i$ have the same leading term
$n^{2k_i}/(k_i!)^2$. The endpoints each contribute one. Precisely
$\kappa$ levels have $k_i=d$ and every other level has size
$O_r(n^{2d-2})$. The same endpoint pair works at all levels in
\eqref{eq:lower}, so summing proves~\eqref{eq:size}.
\end{proof}

\Needspace{14\baselineskip}
\subsection{An exact count for the alternating interiors}
For a single selected rank the flag $h$-number differs from the level size
by one. This lets us compare the leading term in~\eqref{eq:size}
with that for the family in Theorem~\ref{th:positive}.

\begin{proposition}\label{cand:single}
In $[P_n,P_{n+r}]$, fix $1\le i<r$, put $m=t+i$ and $k=\min(i,r-i)$.
Then
\begin{equation}\label{eq:single}
 h_{\{i\}}=\sum_{s=1}^{k}
 \left(\binom ms^{\!2}-\binom{m+2}{s+2}\binom{m-2}{s-2}\right),
\end{equation}
where a binomial with a negative lower index is zero and we omit
the subtracted term for $s<2$. The degree in $t$ is
$2k$, and the coefficient of $\binom{t}{2k}$ is
\[
 \binom{2k}{k}-\binom{2k}{k-2}
   =\frac{1}{k+2}\binom{2k+2}{k+1}=\operatorname{Cat}_{k+1}.
\]
\end{proposition}
\begin{proof}
Removing the outside $U,D$ gives exactly the balanced words of
semilength $m$ with minimum height at least $-1$ and $p=m-s$ peaks,
$0\le s\le k$, by~\eqref{eq:tests}. Take $U$ east and $D$ north,
starting at $(1,0)$. The paths end at $(m+1,m)$, stay in $x\ge y$
and have $p$ east-to-north turns. For $m\ge2$ their number at fixed
$p$ is the classical turn count
\cite[Theorem~1, (1.2)]{KM1993},
\cite[Theorem~10.14.1, (10.124)]{K2015}.

Indeed, the condition $p\ge m-k$ says that the original path
contains $P_{m-k+1}$. Thus one could count the level by subtracting
avoiders as in \cite[\S2.2.3]{Cervetti}. The two-row reflection
below gives the summands directly. The turns are
specified by increasing rows $X\subseteq[2,m+1]$ and
$Y\subseteq[0,m-1]$, each with $p$ entries. Between turns the path
runs north and then east, also allowing empty runs at the ends.
Put $X_0=1$, $Y_{p+1}=m$. The valleys require $Y_{j+1}\le X_j$
for $0\le j\le p$. Equivalently,
$|Y_{\le u}|>|X_{\le u}|$ for every integer $1\le u<m$,
where the subscript retains entries at most $u$. Indeed use
$j=|X_{\le u}|$ in one direction and $u=X_j$ when $X_j<m$ in the other.

For a bad pair the difference starts nonnegative at $1$ and changes
by at most one per step. At its first zero $u$ put
$A=Y_{\le u}\cup X_{>u}$ and $B=X_{\le u}\cup Y_{>u}$.
For $v\le u$, the new difference $|A_{\le v}|-|B_{\le v}|$ equals
the original $|Y_{\le v}|-|X_{\le v}|$. This exchange gives $p$-subsets $A\subseteq[0,m+1]$ and
$B\subseteq[2,m-1]$. Conversely $|A_{\le u}|-|B_{\le u}|$ is
nonnegative at $1$ and nonpositive at $m-1$. It has a first zero,
preserved by the exchange. This proves the bijection. Subtracting
the bad pairs from $\binom mp^2$ gives the summand
in~\eqref{eq:single}. The sole word for $s=0$ cancels the subtraction
in $h_{\{i\}}=N_i-1$. For $m=1$ the two words are $UD,DU$ and
$h_{\{i\}}=1$. Only $s=k$ can contribute degree $2k$. Multiplication
of its leading power coefficient by $(2k)!$ gives the stated positive
difference.

For $r\ge4$ the central levels have $k=d\ge2$. The second binomial
in the difference is positive, so each leading power coefficient is
strictly less than $1/(d!)^2$.
\end{proof}

At $n=18$ and $r=4$ the following counts illustrate the distinction.
The first row gives the levels for $P_{18},P_{22}$. The second
counts the subfamilies in~\eqref{eq:lower} and already has a larger
total. The last counts the full levels for $Q_{2,18},Q_{2,22}$.
\[
\begin{array}{@{}c|rrrrr|r@{}}
 i&0&1&2&3&4&\text{Total}\\ \hline
 P&1&325&23\,618&401&1&24\,346\\
 Q_{\rm sub}&1&290&23\,734&362&1&24\,388\\
 Q&1&325&24\,077&362&1&24\,766
\end{array}
\]
For an independent enumeration, insert one letter of each kind
in the lower word for level one. For levels two and three delete two
or one of each kind, respectively, from the upper word. Keep distinct
Dyck words passing the other endpoint test.

\section{Eventual polynomiality of the maximum size}\label{ult:sec}

We prove Theorems~\ref{cand:size} and~\ref{cand:shape}. Clearly
$I_0(n)=1$ and $I_1(n)=2$. Take $r=2d+e\ge2$ and $N=n+r$.
The leading term in~\eqref{eq:size} allows too many missing words
to constrain the ends. We first match the bounds through degree
$2d-1$. This will force, for $r\ge4$, a long alternating middle
with only bounded ends. A second use of greedy embeddings then
counts each of the finitely many families. All estimates below are
uniform in the endpoints, with constants allowed to depend on $r$.
Reflection reverses the word and interchanges $U,D$, preserving
containment and the Dyck condition.

A related use of alternating segments occurs in the preprint
contributed by Yiheng Fang~\cite[Theorem~1, Lemmas~4--6 and \S4]{FangHexagon}.
There the two binary words have equal length and a prescribed upper
bound on their longest common subsequence length. For a fixed range
of deletion radii, extending a long jointly alternating segment
multiplies the generating function for common outputs by a universal
factor, up to the given degree. Comparing finitely many families
then gives eventual polynomiality. Here the two words have different
lengths. Each intermediate word must contain the shorter word,
embed in the longer one and satisfy every prefix inequality. We
optimize the sum over all levels. The height constraint and the
estimate on missing words will force all departures from alternation
into bounded ends when $r\ge4$.

\subsection{Two comparison families}

Take $bc=UD$ in~\eqref{eq:tests}, so $p(w)$ counts the peaks of $w$.
The run count in Section~\ref{sec:size} also works without balance.
A word with $u$ rises, $v$ falls and $p$ peaks has $p$ nonempty
runs of each letter, apart from a possible initial run of falls and
final run of rises. Distributing the excess of each letter gives
$\binom up\binom vp$ words. After removing the peaks, $v-p$ falls
remain, so every prefix has height at least $-(v-p)$.

Let $\mathcal D_B$ consist of all distinct words obtained by
deleting $d$ letters of each kind from $B$, and $\mathcal E_A$ of
all balanced extensions of $A$ by $d$ of each kind that begin in $U$
and end in $D$. Write $D_B,E_A$ for their sizes. Every word at
level $r-d$ belongs to $\mathcal D_B$. For odd $r$ we also use
$\mathcal E_A$ at level $d$. In the latter count we can match the
ends of $A$, for $n\ge1$, at the two outside positions. The expansion count
in~\eqref{eq:upper} with $n-1$ in place of $n$ gives
\[
 E_A=\sum_{j=0}^d\binom{n-1+d}{j}^{\!2}.
\]
A comparison word outside the interval is \emph{missing}. It may
fail the height test or the other containment test.

The first bound below is~\cite[\S2, (2)]{HeGrowth} with $d$ deletions
of each letter. We refine it to control the second term.

\begin{lemma}\label{ult:descent}
Put $p=p(B)$, $q=N-p$. Then $D_B\le\binom{p+d-1}d^2$.
For $p\ge d$ we also have
\begin{equation}\label{ult:fine}
 D_B\le\sum_{j=0}^d\binom{p-d}{j}^{\!2}
        +(4q+1)\binom{2N-2}{2d-2}.
\end{equation}
\end{lemma}
\begin{proof}
There are $p$ runs of each letter. Distributing the deletions among
these runs gives the first bound. For the second, mark the omissions
in the leftmost occurrence of each word. Set aside masks omitting both
members of any of the following pairs. There are $2q$ adjacent equal
pairs, at most $2q$ pairs of successive run ends whose second run has
length at least two, and one final pair of positions.
This costs at most the last term in~\eqref{ult:fine}.

In a remaining mask an omission must be a run end, since otherwise
its successor would also be omitted. Two consecutive runs cannot both
lose their ends. If the second run were a singleton, two adjacent
unlike letters would be skipped. One would have matched the next
request unless the whole remaining suffix was skipped, in which case
the final pair was omitted. Now replace each run by one letter and
omit that letter if its run lost its end. In $Z_p$ these omissions
are isolated, so the mask is still leftmost. Its word therefore
recovers the mask and the original omissions. The peak tests count
the possible compressed words by the sum in~\eqref{ult:fine}.
\end{proof}

\subsection{Meeting the bounds through the second term}

Use the notation
\[
 D_0=\binom{N-2d}{d}^{\!2},\qquad E_0=\binom{n-1+d}{d}^{\!2}.
\]
\begin{lemma}\label{ult:odd}
For some constant $C_r$ and all sufficiently large $n$,
\[
 I_r(n)\ge D_0+eE_0-C_r n^{2d-2}.
\]
\end{lemma}
\begin{proof}
For even $r$, take the endpoints $U^dZ_{n-d}D^d$ and $U^dZ_{N-d}D^d$.
The middle words $U^d wD^d$ with $w$ balanced of semilength $n$ and
$n-d$ peaks give $D_0$ distinct elements by the peak tests and the
height bound.

Now let $r=2d+1$, $m=n-3d\ge0$, $M=m+r$ and take
\[
 L=(UUD)^d,\quad R=(UDD)^d,\quad A=LZ_mR,\quad B=LZ_MR.
\]
We use two elementary families of middle words. In the first row below
delete $a$ rises and $b$ falls from $Z_t$, where $t\ge a+b$. In the
second row insert these letters. In each case impose the indicated
peak count. The formulas follow from the two tests above.
\[
\begin{array}{c|ccc|c}
 & u&v&p&\#\\ \hline
 -&t-a&t-b&t-a-b&\binom{t-a}b\binom{t-b}a\\
 +&t+a&t+b&t&\binom{t+a}a\binom{t+b}b
\end{array}
\]
Minimum heights are bounded below by $-a$ and $-b$ respectively.
Define
\[
 \Phi(x,h)=\binom xd^{\!2}+2h\binom xd\binom{x-1}{d-1}.
\]

\emph{Upper central level.}
For deletions confined to $Z_M$, take only the middle words with
$p=M-2d=m+1$ peaks. The first row with $a=b=d$ gives
$\binom{M-d}d^2$ such words, each containing $Z_m$.
Alternatively, delete one letter from $L$, giving $2d$ distinct
shortenings $L'$ indexed by the run. Indeed two deletions agree exactly when
the segment between them, including both sites, is constant. Delete the remaining $a,b$
in the middle, where $\{a,b\}=\{d-1,d\}$. Use $UD\,w$ with $w$
from the first row at $t=M-1$. It has $m+2$ peaks including the
initial $UD$. Discarding the damaged block leaves $d-1$ intact copies
of $UUD$, so $L\preceq L'Z_2$. There remain enough peaks for $Z_m$.
The shortened prefix stays nonnegative, since every nonempty
prefix of $L$ had positive height. The height after $L'$ is at least $a$, and the middle ends at height
$d$ before $R$. The prefix of length $|L|$ now ends in $U$, exposing
the change on the left, and its first $|L|-1$ letters recover $L'$.
The reflected family leaves $L$ intact and changes the right end.
Thus all three families are disjoint. Each of the $4d$
choices gives $\binom{M-d}d\binom{M-d-1}{d-1}$ words. Together these
families give $\Phi(M-d,2d)$.

\emph{Lower central level.}
For insertions in $Z_m$ alone, count only middle words with $p=m$
peaks. Taking $a=b=d$ in the second row gives $\binom{m+d}d^2$
words using $m+2d=M-1$ slots.
For a change on the left, insert the opposite letter before any letter of
$L$ except the first. The first disagreement recovers the insertion
site. The changed block is $DUUD$, $UDUD$ or $UUUD$, each a subword
of $(UUD)^2$. Thus the new left part embeds in
$(UUD)^{d+1}\preceq LZ_2$, since $UUD\preceq UDUD$. Inserting a
fall is legal because every nonempty prefix of $L$ has positive height.
Use the second row at $t=m$ for the remaining $a,b$ insertions.
The word needs $m+2d-1=M-2$ slots and the new left part ends at
height at least $b$. Again the middle ends at height $d$. Only a left insertion changes
the first $|L|$ letters, and only a right insertion changes the last
$|R|$. Each of
the $2(3d-1)$ choices on the two sides contributes
$\binom{m+d}d\binom{m+d-1}{d-1}$ words. Thus we have
$\Phi(m+d,3d-1)$ words.

For fixed $h$, Pascal's identity gives
$\Phi(x,h)=\binom{x+h}d^2+O_d(x^{2d-2})$ for the two values of $h$
used here. Indeed the shift adds $h\binom{x-1}{d-1}$ to $\binom xd$
up to a polynomial of degree at most $d-2$, zero for $d=1$.
The two shifted arguments are $N-2d$ and $n-1+d$.
\end{proof}

\subsection{A long alternating segment at the required height}

The bounded peak deficit of~\cite[\S4]{HeGrowth} controls the number
of equal adjacencies. We now constrain their positions.
Fix a maximizing pair $A,B$ for large $n$. Abbreviate $N_i=N_i(A,B)$.
Subtract the bound $eE_A$ and the estimate for the other levels
from Lemma~\ref{ult:odd}. Since $E_A=E_0+O_r(n^{2d-2})$, this gives
\[
 D_B\ge N_{r-d}\ge D_0-O_r(n^{2d-2}).
\]
Lowering the
upper argument of $\binom{N-2d}{d}^2$ by one costs order $n^{2d-1}$.
If $q\ge3d+1$, the first bound of Lemma~\ref{ult:descent} has
$p+d-1\le N-2d-2$, a contradiction. Thus $q\le3d$, so $p\ge d$
for large $n$. In~\eqref{ult:fine} all terms except $j=d$ now total
$O_r(n^{2d-2})$. If $q\ge d+1$, even that term has $p-d\le N-2d-1$,
again a contradiction. Hence $q\le d$.

Choose an occurrence of $A$ in $B$. Break its matched positions at
the $2r$ omissions and at the $2q$ equal adjacencies of $B$. There
are at most $2r+2d+1$ contiguous alternating pieces. In a longest
piece, retaining two outside pairs as buffers, choose
\[
 B=L Z_m R,\qquad m=\Omega_r(n),
\]
where $L$ ends in $D$, $R$ begins with $U$ and every position of $Z_m$
is matched. Let $H$ be the height of $L$. It equals the number of
$UU$ adjacencies in $L$ minus the number of $DD$ adjacencies there,
so $H\le q$. If $H<d$, choose $d$ slots in the first half of $Z_m$
and remove their rises, and $d$ slots in the second half and remove
their falls. The choices are recoverable because lengths are fixed
and each half keeps every letter of the opposite kind. These
$\Omega_r(n^{2d})$ words have negative height at the middle cut.
But $D_B=D_0+O_r(n^{2d-1})$, and the actual level has size at least
$D_0-O_r(n^{2d-2})$. Thus $H=q=d$. Every $UU$ is in $L$ and every
$DD$ is in $R$.

In particular the leading summand of~\eqref{ult:fine} now equals
$D_0$. Together with Lemma~\ref{ult:odd} and the estimate on the other
levels this proves~\eqref{ult:two}. In fact
\begin{equation}\label{ult:loss}
 (D_B-N_{r-d})+e(E_A-N_d)=O_r(n^{2d-2}).
\end{equation}
Both terms are nonnegative. There are constants $K_r,n_0(r)$ such
that for every $n\ge n_0(r)$ and every maximizing pair at most
$K_r n^{2d-2}$ words are missing from $\mathcal D_B$, and in odd
rank also from $\mathcal E_A$. For each fixed $c>0$, any subfamily
of either applicable set with at least $c n^{2d-1}$ distinct words
therefore meets the interval as soon as $n\ge n_0(r)$ and $n>K_r/c$.

If $L$ begins with $UD$, remove its first rise and delete $d-1$ rises
and $d$ falls in the two halves of $Z_m$ as before. All
$\Omega_r(n^{2d-1})$ words begin with $D$, a contradiction. Thus $L$
begins with $UU$ and $R$ ends with $DD$. When $d=1$ this forces
$B=P_N$. Deleting one rise and one fall can always leave the
outside letters in place, by using the repeated letters there.
After stripping the outside pair, the upper comparison words have
semilength $N-2$ and at least $N-3$ peaks. Thus $D_B=1+(N-2)^2$
by~\eqref{eq:tests}. In odd rank $E_A=1+n^2$. Taking $A=P_n$
attains these counts by~\eqref{eq:single}. Including the endpoints
gives
\[
 I_2(n)=n^2+3,\qquad I_3(n)=n^2+(n+1)^2+4
\]
for all sufficiently large $n$. The first equality holds for every
$n\ge1$ by~\cite[Proposition~10]{BCFS2021}, since at rank two the
Möbius value is the interval size minus three. He~\cite[\S5]{HeGrowth} proves the second for every
$n\ge1$ using cover counts (see also~\cite[Propositions~2.1 and~2.2]{BFPW2013}).
For both $r=2$ and $r=3$ these bounds force $B=P_N$ when $N=n+r\ge5$.
Indeed, equality requires $(N-2)^2+1$ lower covers of $B$.
For $p\le N-2$ the shortfall is at least one, and for $p=N$ it is
$(N-2)(N-3)/2$. For $p=N-1$ a word with an internal return to height
zero falls short by at least $p-3=N-4$. Only the primitive word
with $N-1$ peaks remains. We retain rank two in the argument below
to determine the lower endpoint as well.

Every fall in $L$ is preceded by a rise. Pairing
them leaves $d$ unpaired rises, the first at the start. Write
\begin{equation}\label{ult:wing}
 L=U Z_{j_1}U Z_{j_2}\cdots U Z_{j_d},
 \qquad j_i\ge0,\quad j_d\ge1.
\end{equation}
For $d\ge2$, every prefix $W$ of $L$ of height
$\eta\in\{0,1\}$ has bounded length. Indeed, if $W$ contains
$j$ falls, delete its $\eta$ unpaired rises to leave $Z_j$,
then delete the rise in any one slot. This gives $j$ distinct
prefixes of height $-1$, distinguished by the index of the fall
whose rise is missing. Delete $d-\eta-1$ rises and $d$ falls in
the two halves of $Z_m$. Since the lengths of all parts are fixed,
we obtain at least $c_r j n^{2d-\eta-1}$ distinct missing words
for a constant $c_r>0$. By~\eqref{ult:loss}, $j\le (K_r/c_r)n^{\eta-1}=O_r(1)$. In
particular $j_1$ in~\eqref{ult:wing} is bounded, by taking
$W=UZ_{j_1}$. The reflected bound holds at the other end.

\subsection{Maximal matching at the two ends}

Match the longest prefix $F$ of $A$ in $L$ and the longest suffix $G$
in $R$. In the chosen occurrence write $A=F_0 Z_m G_0$.
The total extension beyond $F_0,G_0$ is at most
$(|L|-|F_0|)+(|R|-|G_0|)=2r$, so the matches do not meet. Any odd extension on the left would end in $U$ and could
use the last $D$ of $L$ to go one step further. The same parity
argument applies on the right. Write the extensions as $2u_L,2u_R$
and set $k=m-u_L-u_R$. Thus
\[
 A=F Z_k G,\qquad FU\npreceq L,\qquad DG\npreceq R,\qquad s=m-k=u_L+u_R\le r.
\]
In particular, if $A$ embeds in $L' w R'$ with $L'\preceq L$ and
$R'\preceq R$, every embedding places the indicated $Z_k$ entirely
in $w$. Otherwise its first rise would give $FU\preceq L$ or its
last fall would give $DG\preceq R$.

Delete $d,d$ from $Z_m$ by the first row of the earlier count with
exactly $m-2d$ peaks. Of these $\Omega_r(n^{2d})$ words at least one
gives $LwR$ in the interval. Consequently $k\le m-2d$ and $s\ge2d$.
The two ends together have lost $r-s$ of each letter, at most one.

\emph{Even rank.}
Here $s=2d$, $F=L$, $G=R$. Delete the first $D$ of $L$ to get $L'$.
Delete $d$ rises and $d-1$ falls in $Z_m$, keeping the first two
slots intact and imposing the minimum peak count in the remaining
slots. This gives $\Omega_r(n^{2d-1})$ distinct words $L'wR$, with
$p(w)=k+1$. At least one contains $A$. Its copy of $Z_k$ must start
no later than the rise in the second slot of $w$, since starting
later would leave at most $p(w)-2=k-1$ peaks. Hence $L\preceq L'UD$.
Write $L=U^a D V$. Cancelling $U^a$ gives $DV\preceq VUD$.
If $V$ is nonempty it begins with $U$, which must be skipped.
Equal remaining lengths give $DV=V_{>1}UD$, where $V_{>1}$ drops
the first letter of $V$. Thus $V$ has period two, begins with $U$
and ends with $D$. In this case and when $V$ is empty, the height
$d$ of $L$ gives $a=d+1$. Hence $L=U^d Z_j$.
Reflection gives $R=Z_{j'}D^d$. Combining the
alternating segments shows that $(A,B)=(Q_{d,n},Q_{d,N})$. A maximum
exists, so this also proves attainment and uniqueness. This conclusion
concerns the endpoints. The subfamilies in~\eqref{eq:lower} may still
omit elements of the interval.

\emph{Odd rank.}
It remains to treat odd $r\ge5$, so $d\ge2$. The height of $F$ is at least $d$. Otherwise insert $d$ falls after
distinct falls in the first half of $Z_k$ and $d$ rises before
distinct rises in the second half. These $\Omega_r(n^{2d})$ distinct
extensions in $\mathcal E_A$ have negative height at the middle cut.
Both $F$ and $G$ are nonempty since each end lost at most one
letter of each kind.

Write $\widehat F$ for $F$ with a fall inserted after its first
rise. In $Z_k$ insert $d$ rises and $d-1$ falls, keeping the first
and last slots intact and requiring exactly $k$ peaks in the new
middle word $v$. This gives $\Omega_r(n^{2d-1})$ elements
$\widehat F vG$ of $\mathcal E_A$. At least one embeds in $B$. Since $v$
starts in $U$ and ends in $D$ and $F\preceq\widehat F$, maximality of the end matches forces
all of $v$ into $Z_m$. It needs $k+2d-1$ slots and starts with a
rise. Therefore
\begin{equation}\label{ult:poke}
 \widehat F\preceq L Z_{s-2d+1}.
\end{equation}
Indeed at most $s-2d+1$ slots can precede the slot containing
the first rise of $v$, and no earlier letter can use that same slot.
The reflected statement applies at the other end.

If $s=2d$ and both lost letters were at one end, the unchanged end,
say $L$, would satisfy $\widehat L\preceq LUD$. For any word
$P=UU T$ the condition $\widehat P\preceq PUD$ forces height one.
Indeed the only skip is one of the first two rises, giving
$DUT=TUD$. Comparison of successive letters forces $T$ to alternate
from $D$ to $D$. This contradicts height $d$ for $L$. Losing a rise
on the left and a fall on the right is excluded by the height of $F$.
Consequently, writing $\delta=r-s\in\{0,1\}$, we obtain $F$ from
$L$ by deleting $\delta$ falls, and~\eqref{ult:poke} becomes
$\widehat F\preceq LZ_{2-\delta}$.

\begin{lemma}\label{ult:cut}
Under these odd-rank conditions write $L=P V$ where $P$ has height
at least two and $V$ begins with $UDUD$. Then $V$ is a power of $UD$
and all $\delta$ deletions occurred in $P$.
\end{lemma}
\begin{proof}
The given deletions split $F=Q W$ with $\epsilon$ deletions in $P$.
The first rise in $V$ survives as the first letter of $W$.
In an embedding of $\widehat Q W$ into $LZ_{2-\delta}$ let $|P|+h$
host letters precede the match of this rise. Here $P$ contains
the first two rises and $|\widehat Q|=|P|+1-\epsilon$. To realize the initial
$UD$ one must skip at least one of the two initial rises, so
$|P|+h\ge|\widehat Q|+1$. The host
must also reserve at least $|W|=|V|-\delta+\epsilon$ letters for $W$.
Thus
\[
                         2-\epsilon\le h\le4-\delta-\epsilon.
\]
Offsets one and three land on falls. If $h=2$ and $\epsilon=0$,
then $\widehat P\preceq PUD$, forcing height one as above.
Hence $h=2$ requires $\epsilon=\delta=1$, while $h=4$ requires
$\epsilon=\delta=0$. In either case $W=V$, and the remaining host
has exactly length $|V|$. The $h$ letters from the start of $V$ up to the match,
excluding the matched letter, spell $Z_{2-\delta}$. Therefore
$V Z_{2-\delta}=Z_{2-\delta}V$. Iterating shows that $V$ begins as
the infinite alternating word and ends in $D$, as claimed.
\end{proof}

In~\eqref{ult:wing} each $j_i$ for $2\le i<d$ is at most one.
Otherwise apply Lemma~\ref{ult:cut} just after the $i$th unpaired
rise. An alternating suffix cannot contain the later unpaired rises.
If $j_d\ge2$, the same lemma shows that the final $Z_{j_d}$ is
unchanged in $F$. If $j_d<2$ the whole left end has bounded length.
Apply reflection on the right. If the common alternating tails have
$u'$ and $v'$ slots, taking zero for an end with no tail to absorb, write
\[
 L=L_1Z_{u'},\qquad F=F_1Z_{u'},\qquad
 R=Z_{v'}R_1,\qquad G=Z_{v'}G_1.
\]
No deletion lies in either tail. Thus $F_1\preceq L_1$ and
$G_1\preceq R_1$ with all four ends bounded. The new middles have
$k+u'+v'$ and $m+u'+v'$ slots, still differing by $s$.

\subsection{Counting a fixed pair of end patterns}

This proves Theorem~\ref{cand:shape}. We can now assume $r\ge4$.
Use only the paired decompositions just obtained. In even rank use
the defining decompositions of $Q_{d,n}$ and $Q_{d,N}$. In odd rank absorb the
common alternating parts at both ends into the two middles together.
Of the finitely many resulting quadruples of bounded ends, retain
those occurring for infinitely many $n$ among maximizing pairs. Write
\[
 A=F Z_{n-a} G,\qquad B=L Z_{n-b}R
\]
with fixed integer shifts determined by the end lengths. These cuts
ensure $F\preceq L$, $G\preceq R$ and $a-b=s\ge0$. Hence each
template gives comparable endpoints for all large $n$. Varying the
number of whole alternating pairs preserves the Dyck condition.

\begin{lemma}\label{ult:template}
For each such template the level sizes, and hence the interval size,
are eventually integer-valued polynomials in $n$.
\end{lemma}
\begin{proof}
Move a fixed number of slots from each side of the upper middle
to the adjacent end, writing $B=L'Z_T R'$ with $T=n-c$, $c\ge a$,
$|L'|\ge |F|+2r$ and $|R'|\ge |G|+2r$. For $X\in[A,B]$ take its
leftmost embedding in $B$, then the leftmost embedding of $A$ in
$X$, as in~\cite[\S1 and \S4.1]{HeCanonical}. Mark the positions of
$B$ by zero for a letter retained in $A$,
one for a letter retained only in $X$, and two for an unused position.
This marking is unique. It suffices that the two successive embeddings
be leftmost. The composite need not be leftmost.

There are $2r$ nonzero marks. Thus every zero in $Z_T$ reads a
letter of the alternating middle of $A$. Keep the markings of $L',R'$
and the sequence of nonzero marks in $Z_T$. Of each intervening or
exterior run of zeros in $Z_T$ keep its length if zero, and otherwise
reduce its length to one or two according to parity. Call these data
the type.

A positive run can vary by pairs while staying positive. Its first
and last letters, net height and minimum height relative to the
initial cut all stay fixed, counting the initial cut itself.
Let $|F|+a_L,|G|+a_R$ be the numbers of zeros in $L',R'$ and let
$z,z'$ count the middle zeros before and after reduction. If the
reduced middle has length $2\tau$, the alternating middle of $A$
has the respective lengths
\[
 a_L+z+a_R=2(n-a),\qquad a_L+z'+a_R=2(c+\tau-a).
\]
Shortening a positive run by two preserves the phase at either join.
Conversely, adding pairs restores the required alternating middle.
Both greedy tests
are unchanged. In fact, a skipped letter is tested only against the
next surviving letter, if present. A changed run survives both
embeddings and has the same first letter. All other tests see the
same neighbours. Thus every type is admissible exactly when its
shortest representative is. This equivalence includes the height
condition on $X$.

Let $h$ count the positive runs of zeros in the middle. The new parameter is $c+\tau\ge a$, and the two
fixed ends still retain at least $|F|$ and $|G|$ zeros. Different
distributions give different words by uniqueness of the two leftmost
embeddings. For $h>0$ a valid type contributes exactly
\[
                         \binom{T-\tau+h-1}{h-1}
\]
when $T\ge\tau$, by distributing the extra pairs among those runs.
For $h=0$ it contributes only at $T=\tau$. There are finitely many
types and $2\tau\le2r+2(2r+1)$. The number of marks of each kind fixes the
level. Summing proves the assertion.

There is also a direct degree check. Between successive positive
runs of zeros in the middle there is a nonempty block of nonzero
marks. Its length is even since the flanking zeros are consecutive
letters of the alternating part of $A$ and have opposite letters in
$B$. The block cannot consist entirely of ones or entirely of twos.
Either would skip both letters before a surviving match in one of the
two greedy tests. Thus each of the $h-1$ blocks uses both kinds of
marks. At level $i$ there are $2i$ ones and $2(r-i)$ twos in total,
giving $h-1\le2\min(i,r-i)$.
\end{proof}

For all sufficiently large $n$, the largest of these finitely many
polynomial values equals $I_r(n)$. Every discarded template occurs only
finitely often among maximizers, and every retained one supplies an
actual interval. Any two distinct polynomials are eventually strictly
ordered by the leading coefficient of their difference. Each counting polynomial is integer-valued
on all integers, since it is a sum of translates of binomial polynomials.
A single one therefore gives $I_r(n)$ throughout a tail. Its degree is
$2d$ by~\eqref{ult:two}. This proves
Theorem~\ref{cand:size}.

\section{Deletion blocks and the leading coefficient at fixed rank}
\label{poly:section}

Let $P_n=U(UD)^{n-1}D$, $n\ge1$, and put $t=n-1$. For $r\ge1$ write
\[
  \mu_r(t)=\mu(P_n,P_{n+r}).
\]
An embedding can always use the first and last letters of the host for the
two outer letters. Thus we may work in $[(UD)^t,(UD)^{t+r}]$ under
subsequence containment $\preceq$, on balanced words of minimum prefix
height at least $-1$. Here height counts $U$ minus $D$. For $n=1$ the
lower inner word is empty.

We now compute the leading coefficient by a second method, independent of
the shelling. Retain the notation of Theorem~\ref{th:positive},
\begin{equation}\label{poly:newton}
  (-1)^r\mu_r(t)=\sum_{j=0}^r a_{r,j}\binom{t}{j}.
\end{equation}

\subsection{Counting strict chains}

We adapt the stepwise marking of~\cite[\S1 and \S4.1]{HeCanonical}
to group chains by the blocks they delete.
In contrast to Section~\ref{sec:positive}, work with the inner words and
number the steps downwards. Consider a strict chain of $k$ steps from
top to bottom.
Embed each new word greedily from the left in the preceding word. Mark
each skipped position of the top word by the step at which it disappears
and each permanent position by $\infty$. Each step deletes equal positive
numbers of $U$ and $D$. The marking encodes the chain uniquely. Indeed,
a deletion is greedy exactly when each skipped letter differs from the
first letter to its right that survives the step, if any. This follows by
scanning the surviving letters from left to right. In addition, every
resulting word must satisfy the height bound.

A \emph{deletion block} is a maximal string of finite marks. Each block
has even length, since the permanent letters retain the alternating phases
of the two endpoints. If the bottom is empty there is just one block.
Write $b$ for the number of blocks, so $b\le r$. Fix the marked blocks,
the parity of each of the $b+1$ intervening or exterior permanent runs,
and whether the last run is empty. Call this a type. There are finitely
many types since there are $2r$ deletions and $k\le r$. The initial run has
minimum length $0$ or $1$. Internal runs and a nonempty last run have
minimum length $1$ or $2$.

Adding two letters to any variable run preserves the greedy test. It also
preserves the net height and minimum relative height of that run, counting
the initial cut. In particular an empty initial run can grow by $UD$.
Conversely, shortening an internal or nonempty final run retains its
first letter, the next permanent match after the preceding block.
Only the initial run can shrink to zero, and no block precedes it.
The permanent letters still give the alternating bottom. Thus it suffices
to test the shortest representative of each type with an even total number
of permanent letters.

Let $s=b+1$ if the last run is nonempty and $s=b$ otherwise. There are
$s$ variable runs, of total minimum length $2c\le 2s-1$. Thus $c\le s-1$.
For every admissible type the number of chains is
\begin{equation}\label{poly:stars}
 \binom{t+s-1-c}{s-1}
   =\sum_{j=0}^{s-1}\binom{s-1-c}{s-1-j}\binom{t}{j}.
\end{equation}
Indeed, distribute $t-c$ pairs among the runs. For $0\le t<c$ the left
side vanishes since its upper argument lies between $0$ and $s-2$.
This proves polynomiality of degree at most $r$ even for each prescribed
sequence of rank differences. Expanding the Möbius recurrence gives
weight $(-1)^k$ to each strict chain, proving \eqref{poly:newton}.

This argument bounds the degree independently of the shelling. It gives
a signed sum. Nonnegativity in the binomial basis comes from
Section~\ref{sec:positive}.

\begin{proposition}\label{cand:gap}
With $\deg 0=-\infty$, let $g$ be the largest gap between successive members of
$S\cup\{0,r\}$. In the family of Theorem~\ref{th:positive},
\[
 \deg_t h_S\le\min\{r,2(r-g)\}.
\]
\end{proposition}
\begin{proof}
For $T\subseteq S$ the strict chains counted by $f_T$ have a step of
size at least $g$, since omitting ranks can only merge gaps. Fix such
a step. Exactly $s-1$ blocks in a type are followed by a permanent
letter. Each of these blocks contains both letters. If the whole block
disappeared in one step, some skipped letter would equal the
immediately following permanent letter, violating leftmostness.
Thus every one of these blocks uses a deletion outside the chosen
step. There are at most $2(r-g)$ such deletions. Apply
\eqref{poly:stars} and sum with the flag signs over $T\subseteq S$.
\end{proof}

\subsection{The contribution of two-letter blocks}

Let $\mathcal B_m$
consist of pairs $(A,B)$ of equally large subsets of $[m]$, ordered by
inclusion in both coordinates, satisfying
\[
  |A\cap[p]|-|B\cap[p]|\le1\qquad(0\le p\le m).
\]
Let $\mu(\mathcal B_m)$ denote its endpoint Möbius value, so
$\mu(\mathcal B_0)=1$.

\begin{proposition}\label{prop:lead}
For $r\ge1$ the coefficient of $\binom{t}{r}$ is
\begin{equation}\label{poly:pair}
 a_{r,r}=(-1)^r\sum_{j=0}^r\binom{r}{j}\mu(\mathcal B_{r-j}).
\end{equation}
\end{proposition}
\begin{proof}
By~\eqref{poly:stars}, only $s=r+1$ contributes to $a_{r,r}$, with unit top coefficient per type before signs. All $r$ blocks then have length
two and each is followed by a permanent letter equal to its left letter.
Hence the left letter must be deleted strictly before the right one,
which also suffices for greediness. Write $\alpha_i,\beta_i$ for the
deletion times of $U,D$ in block $i$. They are distinct and determine
the block orientation. These orientations determine the initial and
internal run parities, and even total length fixes the last parity.
There is no further multiplicity in the type.

After step $j$ put $A_j=\{i\mid \alpha_i\le j\}$ and
$B_j=\{i\mid \beta_i\le j\}$. The permanent run after block $p$, including
its initial cut, had minimum height zero in the top word.
Indeed, the first letter of this nonempty run joins heights zero and one. Its new minimum is
$|B_j\cap[p]|-|A_j\cap[p]|$. An intact block has the original heights
shifted by the imbalance before it. A block of at most one remaining
letter has its minimum at a boundary. The initial run starts at zero.
Consequently the height test is precisely $(A_j,B_j)\in\mathcal B_r$ for
all $j$. At each strict step, equally many indices enter each set, and this
number is positive. Conversely, the entry times reconstruct the marked
blocks and the forced parities. The types are therefore in bijection with strict chains from bottom to
top in $\mathcal B_r$ with no index entering both sets at the same step.

Let $W_m(z)$ count weak chains from bottom to top in $\mathcal B_m$
in $z$ steps, and let $V_r(z)$ impose the additional prohibition above.
Both are polynomials since a strict chain of $k$ steps contributes
$\binom{z}{k}$, by choosing the steps at which it changes. Hence
$W_m(-1)=\mu(\mathcal B_m)$, the endpoint Möbius value, and
$a_{r,r}=(-1)^r V_r(-1)$ by \eqref{poly:stars}. Here $W_0=1$.
Require simultaneous entry in both coordinates for each of $j$ specified
indices. Their entry times can be chosen independently. Removing them preserves the prefix tests
since each removed index contributes zero to every imbalance. The remaining
indices keep their order, and reinsertion just repeats some prefix differences. Inclusion and exclusion therefore give
\[
 V_r(z)=\sum_{j=0}^r(-1)^j\binom{r}{j} z^j W_{r-j}(z).
\]
Substituting $z=-1$ gives~\eqref{poly:pair}.
\end{proof}

Omitting the prefix test gives the Segre square of a Boolean lattice
\cite{BjornerWelker2005,LiSundaram2026}. Here the prefix test is essential.
Equation~\eqref{poly:pair} gives the top binomial coefficient. In the
ordinary power basis $[t^r]M_r(t)=a_{r,r}/r!$.

\subsection{An increasing chain under the prefix condition}
For the unrestricted Boolean square, counting permutation pairs with
no common ascent goes back to Stanley~\cite[Example~1.2, Theorem~3.1]{Stanley1976}.
For product labels see Li~\cite[Corollary~2.5, Proposition~2.8 and \S5]{Li2023}
and Li and Sundaram~\cite[\S2]{LiSundaram2026}. For $\mathcal B_m$,
fix the outer $UD$ in $U(UD)^mD$. Keep the inner $D_i$ for $i\in A$
and $U_i$ for $i\in B$. At the end of slot $p$ the height is
$1+|B\cap[p]|-|A\cap[p]|$, and a retained rise cannot lower it.
Thus $\mathcal B_m$ is exactly the interval of legal position sets
above this embedding. He's shelling~\cite[Appendix~B]{HeLiteral}
already applies. In each subinterval the first chain adds the rises
and the falls in increasing order within each coordinate.
We use the latest fall and earliest rise, the two extreme choices
in the completion rule of~\cite[\S3]{HeLiteral}. The resulting labels
relate chains without ascents to the coefficients in~\eqref{poly:pair}.

\begin{proposition}\label{cand:el}
Give a cover of $\mathcal B_m$ adding $x,y$ in the two coordinates
the label $(-x,y)$ in the product order. An ascent at $i$ means
$x_i>x_{i+1}$ and $y_i<y_{i+1}$. Incomparable labels do not form an
ascent. This is an EL-labelling,
so each interval is shellable. If $\Phi_m$ counts the maximal chains of
$\mathcal B_m$ having no ascent, then
\begin{equation}\label{eq:fall}
 \Phi_m=(-1)^m\mu(\mathcal B_m)
     =1+\sum_{j=2}^{m}\binom mj a_{j,j}\qquad(m\ge0).
\end{equation}
\end{proposition}
\begin{proof}
Fix an interval with upper endpoint $(C,D)$. From a current pair
$(A,B)$ take $y=\min(D\setminus B)$ and any $x\in C\setminus A$.
For a prefix containing $y$, the gain in the second count offsets
any gain in the first. In a shorter prefix the second count is
already final and the first cannot exceed its final value.
Thus this step stays in the interval. Iteration refines every
comparable pair, so the covers add one element on each side.

Now always take $x=\max(C\setminus A)$. Each label coordinate
has distinct entries along the chain. An ascent therefore requires
both a decrease in $x$ and an increase in $y$. These conditions
force the indicated chain. At the first disagreement its label is
strictly less in the product order than the competing label.
This proves the EL property. A linear extension of the lexicographic
partial order on whole label words
gives a shelling, and the no-ascent count gives the first equality
in~\eqref{eq:fall} by~\cite[\S5, Proposition~5.7, Theorem~5.8]{BW1996}.

One can also see the count directly. For $m\ge1$, complete each
chain on internal ranks $S$ by the unique rising chain in each gap.
This is a bijection onto maximal chains whose non-ascent positions
are all in $S$, with inverse given by restriction. Boolean inversion
at $S=[m-1]$ counts chains with no ascent. For $m=0$ the empty
sequence of labels contributes one.

Put $b_0=1$ and $b_j=a_{j,j}$ for $j\ge1$. Proposition~\ref{prop:lead}
reads $b_m=\sum_{j=0}^m(-1)^{m-j}\binom mj \Phi_j$.
Binomial inversion and $b_1=0$ give the last equality.
\end{proof}
For $m=2$ the no-ascent pairs of coordinate permutations are
$(12,12)$, $(12,21)$ and $(21,21)$. Only the second has $x\ne y$
at every step. Thus $\Phi_2=3$, whereas inversion gives $a_{2,2}=2$.
This EL-labelling concerns only the auxiliary poset.

\subsection{An explicit rank-four calculation}

\begin{corollary}\label{poly:four}
For every $t=n-1\ge0$,
\[
 \mu_4(t)=15+140t+374\binom t2+390\binom t3+141\binom t4 .
\]
\end{corollary}
\begin{proof}
First ignore the prefix test in $\mathcal B_m$. The resulting endpoint
values satisfy $q_0=1$ and $q_m=-\sum_{i<m}\binom{m}{i}^2 q_i$ by the
recurrence at the top. Thus $(q_1,q_2,q_3,q_4)=(-1,3,-19,211)$.
A violation needs at least two elements of $A\setminus B$ in a prefix
and two of $B\setminus A$ after it. Hence all pairs pass for $m\le3$.
At $m=4$ only $(\{1,2\},\{3,4\})$
fails. Its lower and upper intervals each have value $q_2$. Chains through
it contribute $q_2^2$, by splitting there. Hence
$\mu(\mathcal B_4)=211-9=202$, and \eqref{poly:pair} gives
$a_{4,4}=202-4\cdot19+6\cdot3-4+1=141$. Replacing the restricted order by the full Segre square would give $150$.

By~\eqref{poly:newton} it remains to find four consecutive values.
Let $S,T,V$ be the three internal levels in increasing order, and put
$Z=(UD)^{t+2}\in T$. Use~\eqref{eq:tests} with $bc=UD$. For $w\in S$ we have
$p(w)\ge t$ and hence $|w|-p(w)\le t+2$. For $w\in V$ we have
$p(w)\ge 2(t+3)-(t+4)=t+2$. Thus every element of
$S$ lies below $Z$ and every element of $V$ above it. Chains avoiding
$T\setminus\{Z\}$ cancel by toggling $Z$. For $X\in T$ write $L_X,R_X$
for the numbers of words below and above it in $S,V$, respectively.
Summing the choices on both sides of the remaining middle words gives
\[
 \mu_4(t)=\sum_{X\in T\setminus\{Z\}}(L_X-1)(R_X-1).
\]

For $i=0,1$ let $Q_i$ be the subtotal at $p(X)=t+i$. These cases exhaust
$T\setminus\{Z\}$. In Table~\ref{tab:four}, $N$ lists the counts at
$p=t$ and $(L,R)=(1,4),(2,4),(4,4)$. The three entries of $M$ count
$p=t+1$ and $(L,R)=(2t+j,2t+6)$ for $j=0,1,2$. These lists exhaust the pairs for $0\le t\le3$.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\captionof{table}{Middle-level counts and Möbius values in rank four.}\label{tab:four}
\smallskip
\begin{tabular}{@{}rccrrr@{}}
\toprule
$t$ & $N$ & $M$ & $Q_0$ & $Q_1$ & $\mu_4(t)$\\
\midrule
0 & $(0,0,0)$  & $(0,1,3)$  & 0   & 15   & 15\\
1 & $(1,2,1)$  & $(1,5,3)$  & 15  & 140  & 155\\
2 & $(3,10,8)$ & $(4,9,3)$  & 102 & 567  & 669\\
3 & $(6,28,31)$& $(9,13,3)$ & 363 & 1584 & 1947\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
To reproduce a row, at semilength $m=t+1,t+2,t+3$ take
$\max(t,2m-t-4)\le p\le m$. Write
\[
 D^{b_0} U^{a_1}D^{b_1}\cdots U^{a_p}D^{b_p} U^{a_{p+1}}.
\]
Start the $p$ internal pairs of exponents at one and the two exterior
exponents at zero. Distribute $m-p$ extra copies of each letter among
its $p+1$ exponents, retaining words with height at least $-1$ after
each $D$ run. This enumerates each level exactly once by the two peak
tests above. Count $L,R$ by matching each shorter word from the left.
For example at $t=0$ the four words other than $Z$ are $UUDD,UDDU,DUUD,DUDU$.
All have $R=6$ and only the first has $L=1$. The initial forward
differences of orders zero through three are $15,140,374,390$. Together
with $a_{4,4}$ these determine the formula by \eqref{poly:newton}.
\end{proof}

\Needspace{16\baselineskip}
\section{Further questions}
The exchange in Proposition~\ref{prop:old} remembers how a face
was reached from the top. Can the dependence on this history be
organized into a CL-labelling, or avoided by an EL-labelling of the
Dyck pattern poset? The product labels in Section~\ref{poly:section}
use the two subset coordinates available in the auxiliary poset.

For fixed integers $n\ge1$ and $r\ge4$, which comparable pairs
$(A,B)$ of semilengths $n,n+r$ maximize $|\mu(A,B)|$? Theorem~\ref{th:positive}
counts homology facets in a specified interval. The comparison in
Section~\ref{sec:size} concerns the number of vertices, which by
itself does not compare the numbers of homology facets.

The size question of~\cite[\S4]{BCFS2021} also leads to a more
precise problem. For each odd $r\ge5$, can one explicitly list all
families of endpoints that eventually attain $I_r(n)$? The argument
in Section~\ref{ult:sec} proves finiteness without giving this list. The construction
that matches the first two terms need not decide that comparison.
Even when the maximizing endpoints are known, it would be useful
to determine the full polynomial $p_r$ explicitly and the least
threshold from which it applies.

\Needspace{36\baselineskip}
\section*{Appendix A. Finite checks in ranks three and four}
The following Python code for Table~\ref{tab:small} uses unstripped
words. The first return decomposition generates each path once.
A single iterator tests subsequence containment from left to right.
\begin{codeblock}
from functools import cache
@cache
def paths(k):
    if k == 0:
        return ('',)
    return tuple('U'+x+'D'+y for i in range(k)
                 for x in paths(i) for y in paths(k-1-i))
def le(x, y):
    stream = iter(y)
    return all(c in stream for c in x)
def value(a, b, n):
    S, T = ([x for x in paths(k) if le(a,x) and le(x,b)]
            for k in (n+1, n+2))
    return -1+len(S)+len(T)-sum(le(x,y) for x in S for y in T)
for n in (1,2,3):
    A, B = paths(n), paths(n+3)
    v = {(a,b):value(a,b,n) for a in A for b in B if le(a,b)}
    hits = sorted(p for p,z in v.items() if abs(z)==(2*n+1)*n*n)
    print(n,len(A)*len(B),len(v),min(v.values()),max(v.values()),
          len(hits),hits)
\end{codeblock}
For Table~\ref{tab:four}, the same routines on unstripped words
give the frequency of each triple $(p(X),L_X,R_X)$ after removing
the two outside letters for the peak count.
\begin{codeblock}
from collections import Counter
for t in range(4):
    a, b = ('U'+'UD'*j+'D' for j in (t,t+4))
    S, T, V = ([w for w in paths(m) if le(a,w) and le(w,b)]
               for m in (t+2,t+3,t+4))
    C = Counter((x[1:-1].count('UD'), sum(le(y,x) for y in S),
                 sum(le(x,y) for y in V))
                for x in T if x[1:-1] != 'UD'*(t+2))
    print(t, sorted(C.items()))
\end{codeblock}

\clearpage
\section*{Appendix B. Scope of verification}
The directory \texttt{anc/} contains the Lean sources for three joint
statements. The checker combines the standalone files with the lines
of source code in four JSON files. To extract all 269 Lean files
into a new directory, run \texttt{python3 anc/check.py --extract src}. Words are Boolean lists ($U$ is true), inclusion
is sublist inclusion and incidence sums count distinct words.
In the first group, \texttt{Goal.lean} specifies the conjunction of three
basic targets independently of \texttt{research\_result} in \texttt{Proof.lean}.
\texttt{ShellStatement.requested} asserts purity, the order with the one-vertex
exchange property and the weak sign rule in Theorem~\ref{th:shell}.
It includes strict sign on the stated family for $r\ge2$.
\texttt{WitnessStatement.requested} uses actual chains and rank sets
for the expansion, differences and bounds of Theorem~\ref{th:positive}.
\texttt{Statement.requested} gives the universal inequality and the
signed attaining value of Theorem~\ref{th:three}.

The file \texttt{ExtraGoal.lean} gives the target of
\texttt{paper\_supplement}. Its claims include rank one, the comparison of the
two lower bounds and Corollary~\ref{poly:four}. The last uses
Theorem~\ref{th:positive} and five incidence evaluations
($0\le t\le4$, $\mu_4(4)=4520$).

In \texttt{LeadGoal.lean} the target of
\texttt{Dyck.Lead.leading\_coefficient} is Proposition~\ref{prop:lead}.
The formal proof counts weak chains independently of the deletion
blocks. Split the bottom inner word into $UD$ pairs. Each higher row
matches the preceding blocks greedily, taking the shortest successive
prefixes. The $r$th difference at zero selects $r$ nonconstant columns.
Each grows from $UD$ via $UUD$ or $DUD$ to $UDUD$, so its two growth
times differ. Evaluation at $-1$ recovers the Möbius value.

\begingroup\raggedright\smallskip\noindent\textit{Joint statements.}
\texttt{FourthGoal.lean} specifies
\texttt{FourthStatement.requested}. In addition to the preceding
claims it includes the equality cases in Theorem~\ref{cand:eq},
the leading estimate~\eqref{eq:size}, the single-rank formula,
the gap bound and the assertions for the auxiliary poset.

\texttt{UltimateGoal.lean} specifies
\texttt{UltimateGoal.requested}. Its six parts concern eventual
polynomiality, the exact degree and leading coefficient, small ranks,
the even maximizers, endpoint rigidity and counts with fixed ends.
The maximum ranges over both endpoints. The power coefficients
have a common positive denominator. For the last part both alternating
segments grow by the same parameter, with any fixed difference
absorbed at an end.

In \texttt{Companion.lean}, \texttt{Companion.requested} specifies the two-sided error bound
in~\eqref{ult:two} and a rational power formulation using a second
definition of the maximum.

Separate clean builds with Lean~4.19.0 and kernel replays from
\texttt{Init} checked all three joint statements. The axiom dependencies
are \texttt{Classical.choice}, \texttt{Quot.sound} and \texttt{propext}.

\par\endgroup
For fixed ends the formal proof takes partial sums of total counts.
Lemma~\ref{ult:template} gives a separate proof by level using
successive embeddings. The joint targets exclude that proof, the
exact counts of the witness subfamilies, classical topological
consequences and detailed tables.

With Python 3.11 or later, Lean 4.19.0 and a compiled search path
for Mathlib v4.19.0 and its dependencies, run the following commands
from the extracted source directory. The first checks file hashes.
The second recompiles the modules and runs the three kernel replays.
\begin{codeblock}
python3 anc/check.py --check-only
python3 anc/check.py --lean /path/to/lean --mathlib /compiled/path
\end{codeblock}

\smallskip\noindent\textit{Use of computational tools.}
OpenAI models in
Codex generated most of the text and contributed to the proof
constructions, Lean formalization, literature search and critical
review. Python was used for independent finite checks.
\clearpage\linespread{1.0}\selectfont
\Needspace{10\baselineskip}
\pdfbookmark[0]{\refname}{biblist}

\end{document}